\documentclass[12pt]{amsart}

\usepackage[margin=1in]{geometry}
\usepackage{microtype}

\usepackage{amssymb}
\usepackage{array}
\usepackage{enumitem}
\setlist[enumerate]{label=(\roman*)}
\usepackage[linktocpage=true,colorlinks,citecolor=blue,linkcolor=blue,urlcolor=blue,pagebackref]{hyperref}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}{Lemma}[section]
\newtheorem{corollary}{Corollary}[section]

\theoremstyle{definition}

\newtheorem{conjecture}{Conjecture}

\theoremstyle{remark}
\newtheorem{remark}{Remark}

\numberwithin{equation}{section}

\hypersetup{pdftitle={A new look at the Goldston--Montgomery correspondence},pdfauthor={Travor Zihao Liu}}

\begin{document}

\title[A new look at the Goldston--Montgomery correspondence]{A new look at the Goldston--Montgomery correspondence}

\author{Travor Zihao Liu}
\address{Department of Mathematics, Stanford University, 380 Jane Stanford Way, Stanford, CA 94305, USA}
\email{tzliu@stanford.edu}



\dedicatory{On the fortieth anniversary of the Goldston--Montgomery correspondence}


\begin{abstract}
Using test functions in the spirit of Rudnick--Sarnak, we establish a direct relation between the form factor of the Riemann zeta function and the variance of primes in short intervals. Under the Riemann hypothesis, we exploit this relation to reformulate the Goldston--Montgomery correspondence and give a proof without recourse to the classical Tauberian arguments. The proof employs tools from real and functional analysis to establish asymptotic formulae uniform over families of test functions and upgrade distributional convergence to pointwise convergence. These tools may be of independent interest.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Let $\frac12+i\gamma$ and $\frac12+i\gamma'$ run over the nontrivial zeros of $\zeta(s)$, and let $N(T)$ be the number of zeros $\frac12+i\gamma$ with $0<\gamma\le T$. The \emph{pair correlation} of the zeros describes the distribution of the differences $\gamma-\gamma'$ normalized by the mean spacing $2\pi/\log T$. In 1973, Montgomery~\cite{MontgomeryPairCorrelation1973} conjectured that
\begin{equation*}
\begin{aligned}
&\lim_{T\to+\infty}{1\over N(T)}\sum_{0<\gamma,\gamma'\le T}g\left({(\gamma-\gamma')\log T\over2\pi}\right) \\
&\qquad=g(0)+\int_\mathbb Rg(x)\left(1-\left({\sin\pi x\over\pi x}\right)^2\right)\mathrm dx
\end{aligned}
\end{equation*}
for suitable test functions $g$. This is the \emph{pair correlation conjecture}. The density integrated against $g$ is the scaling limit of the pair correlation density of the eigenvalues of the circular unitary ensemble (CUE). Thus, this conjecture established a connection between the zeros of $\zeta(s)$ and random matrix theory.

Montgomery studied this conjecture through its Fourier dual, the \emph{form factor}
\begin{equation*}
F(\alpha,T)={1\over N(T)}\sum_{0<\gamma,\gamma'\le T}T^{i\alpha(\gamma-\gamma')}w(\gamma-\gamma'),\qquad w(u)={4\over4+u^2}.
\end{equation*}
The choice of $w$ was a technical convenience, which allowed Montgomery to evaluate $F(\alpha,T)$ by an ad hoc explicit formula. For suitable test functions $g$, Fourier inversion gives
\begin{equation*}
{1\over N(T)}\sum_{0<\gamma,\gamma'\le T}g\left({(\gamma-\gamma')\log T\over2\pi}\right)w(\gamma-\gamma')=\int_\mathbb R\hat g(\alpha)F(\alpha,T)\mathrm d\alpha.
\end{equation*}
The rapid decay of $g$ localizes the difference $\gamma-\gamma'$ to the scale $1/\log T$, where $w(\gamma-\gamma')=1+o(1)$, so this extra weight does not affect the limit in the pair correlation conjecture. Therefore, the asymptotic behavior of $F(\alpha,T)$ on the support of $\hat g$ determines the pair correlation of the zeros tested against $g$. Assuming the Riemann hypothesis (RH), Montgomery~\cite[Theorem]{MontgomeryPairCorrelation1973} showed that
\begin{equation}\label{eq:montgomery-ramp}
F(\alpha,T)=(1+o(1))T^{-2\alpha}\log T+\alpha+o(1)
\end{equation}
locally uniformly for $\alpha\in[0,1)$. Since $F(\alpha,T)$ is even in $\alpha$, this gives $F(\alpha,T)\to\delta_0(\alpha)+|\alpha|$ in the sense of distributions on $(-1,1)$, and hence the pair correlation conjecture for $g$ with $\operatorname{supp}\hat g\subset(-1,1)$. On heuristic grounds, Montgomery proposed the \emph{strong pair correlation conjecture}, which states that $F(\alpha,T)=1+o(1)$ locally uniformly for $\alpha\ge 1$. Together with his theorem, it gives $F(\alpha,T)\to\delta_0(\alpha)+\min(|\alpha|,1)$ in the sense of distributions on $\mathbb R$, and hence the pair correlation conjecture. Motivated by the shape of $\min(|\alpha|,1)$, we call the ranges $|\alpha|<1$ and $|\alpha|\ge1$ the \emph{ramp} and the \emph{plateau} respectively.

Pair correlation of zeros is closely related to the distribution of primes. Goldston--Montgomery~\cite{GoldstonMontgomeryPairCorrelation1987} showed that the following statements are equivalent assuming RH:
\begin{enumerate}
\item $\lim_{T\to+\infty}F(\alpha,T)=1$, locally uniformly for $\alpha\ge 1$.
\item For every $\varepsilon>0$, one has\footnote{Goldston--Montgomery stated (ii) with the integrand $|\psi((1+\delta')x)-\psi(x)-\delta'x|^2$. The substitution $1+\delta'=e^\delta$ turns this into the integrand in \eqref{eq:gm-vM}, and since $\delta'=\delta+O(\delta^2)$, the two forms are equivalent. We use the variant with $e^\delta$ for our convenience.}
\begin{equation}\label{eq:gm-vM}
\int_0^X|\psi(e^\delta x)-\psi(x)-(e^\delta-1)x|^2\mathrm dx\sim\frac12\delta X^2\log\frac1\delta
\end{equation}
as $X\to+\infty$ uniformly for $X^{-1}\le\delta\le X^{-\varepsilon}$.
\item For every $\varepsilon>0$, one has
\begin{equation}\label{eq:gm-vA}
\int_0^X|\psi(x+H)-\psi(x)-H|^2\mathrm dx\sim XH\log\frac XH
\end{equation}
as $X\to+\infty$ uniformly for $1\le H\le X^{1-\varepsilon}$.
\end{enumerate}
They proved this by establishing (i)$\iff$(ii) and (ii)$\iff$(iii) separately, where (ii)$\iff$(iii) follows from an elegant analytic argument, while proofs of both (i)$\implies$(ii) and (i)$\impliedby$(ii) invoke Tauberian arguments.

Another development of Montgomery's work concerns the higher-level correlations of zeros. Bogomolny--Keating (1995, 1996)~\cite{BogomolnyKeatingRMTZerosI1995,BogomolnyKeatingRMTZerosII1996} derived the $n$-level correlations of the zeros of $\zeta(s)$ heuristically from the Hardy--Littlewood prime $k$-tuple conjectures, agreeing with the prediction of the CUE. Rudnick--Sarnak (1996)~\cite{RudnickSarnakZeros1996} proved this agreement for test functions with restricted Fourier support. They also generalized the agreement from $\zeta(s)$ to primitive automorphic $L$-functions, subject to a technical hypothesis that was subsequently established in full generality by Jiang (2025)~\cite{JiangHypothesisH2025}. For the pair correlation of the zeros of $\zeta(s)$, the restricted-support statement of Rudnick--Sarnak was already contained in Montgomery's theorem, and what is of particular interest to us is their choice of test functions. In this case, for suitable weights $f$ and every $g\in\mathcal S(\mathbb R)$ with $\operatorname{supp}\hat g\subset(-1,1)$, their result states that
\begin{equation}\label{eq:pc-limit}
\begin{aligned}
&\lim_{T\to+\infty}{2\pi\over\|f\|_{L^2}^2T\log T}\sum_{\gamma,\gamma'}f\left(\frac\gamma T\right)\overline f\left(\gamma'\over T\right)g\left({(\gamma-\gamma')\log T\over2\pi}\right) \\
&\qquad=g(0)+\int_\mathbb Rg(x)\left(1-\left({\sin\pi x\over\pi x}\right)^2\right)\mathrm dx.
\end{aligned}
\end{equation}
Compared to Montgomery's $F(\alpha,T)$, Rudnick--Sarnak introduced smoothing on the individual ordinates through the weight $f(\gamma/T)$, in place of the sharp cutoff $0<\gamma,\gamma'\le T$. Also, Rudnick--Sarnak did not attach weights to the difference $\gamma-\gamma'$.

In the $q$-aspect, the analog of the variance of primes in short intervals is the variance of primes in arithmetic progressions modulo $q$. Testing against $W\in C_c^\infty((0,+\infty))$, the variance quantity is
\begin{equation*}
G_W(X,q)=\sum_{\substack{r\bmod q\\ (r,q)=1}}\left|\sum_{(n,q)=1}\left(\mathbf 1_{n\equiv r\,(q)}-{1\over\varphi(q)}\right)\Lambda(n)W\left(\frac nX\right)\right|^2.
\end{equation*}
Hooley's conjecture~\cite{HooleySequences1975} states that, for every $\varepsilon>0$,
\begin{equation}\label{eq:hooley}
G_W(X,q)\sim\|W\|_{L^2}^2X\log q
\end{equation}
as $X\to+\infty$ uniformly for $X^\varepsilon\le q\le X$.

In 2014, Keating--Rudnick~\cite{KeatingRudnickVariance2014} proved the expected variance asymptotics for primes in short intervals and in arithmetic progressions in the function field setting. Implicit in their proof is the function field analog of the Goldston--Montgomery correspondence, in which both variances are connected to form factors of certain families of Frobenius matrices. While Goldston--Montgomery required Tauberian arguments to relate the form factor and the variance, Keating--Rudnick obtained direct relations between the two quantities (see their Theorems 4.4 and 5.2).

For Hooley's conjecture in the number field setting, the author~\cite{LiuPairCorrelationHooley2026,LiuGoldbachRMT2026} showed that a direct relation between the form factor and the variance $G_W(X,q)$ can be obtained by introducing test functions in the manner of Rudnick--Sarnak. For a Dirichlet character $\chi$ modulo $q$, let $\frac12+i\gamma_\chi$, $\frac12+i\gamma_\chi'$ run over the nontrivial zeros of $L(s,\chi)$ with multiplicity. Under GRH, it was shown that
\begin{equation}\label{eq:hooley-form-factor}
{1\over\varphi(q)}\sum_{\substack{\chi\bmod q\\ \chi\ne\chi_0}}\sum_{\gamma_\chi,\gamma_\chi'}f(\gamma_\chi)\overline f(\gamma_\chi')q^{i\alpha(\gamma_\chi-\gamma_\chi')}={G_W(q^\alpha,q)\over q^\alpha}+O(1)
\end{equation}
as $q\to+\infty$ uniformly for $\alpha\ge1$, where $f(y)=\int_0^{+\infty}W(u)u^{iy-\frac12}\mathrm du$. The left-hand side is the unnormalized form factor for Dirichlet $L$-functions modulo $q$. As with Rudnick--Sarnak, the smoothing is placed on the individual ordinates through the weight $f(\gamma_\chi)$. The relation \eqref{eq:hooley-form-factor} shows that Hooley's conjecture is equivalent to the CUE prediction of the form factor in the plateau. More specifically, for every fixed $B\ge1$, \eqref{eq:hooley} valid uniformly for $X^{1/B}\le q\le X$ is equivalent to
\begin{equation*}
\lim_{q\to+\infty}\left({\|f\|_{L^2}^2\log q\over2\pi}\right)^{-1}{1\over\varphi(q)}\sum_{\substack{\chi\bmod q\\ \chi\ne\chi_0}}\sum_{\gamma_\chi,\gamma_\chi'}f(\gamma_\chi)\overline f(\gamma_\chi')q^{i\alpha(\gamma_\chi-\gamma_\chi')}=1
\end{equation*}
uniformly for $\alpha\in[1,B]$. This may be seen as the analog of Goldston--Montgomery's (i)$\iff$(ii) in the setting of arithmetic progressions.

Thus, for primes in arithmetic progressions, a direct relation of Keating--Rudnick type is also available in the number field setting. It is natural to ask whether a similar relation exists for primes in short intervals. In this paper, we give an affirmative answer.

\subsection{Smoothed form factor}\label{sec:form-factor}

Motivated by the role of smoothing in establishing \eqref{eq:hooley-form-factor}, we reformulate the Goldston--Montgomery correspondence by introducing test functions in the spirit of Rudnick--Sarnak. In order to achieve this, we first need a suitable formulation of the strong pair correlation conjecture.

Throughout the remainder of the paper, we assume RH unless stated otherwise. For $g\in\mathcal S(\mathbb R)$, we write $\hat g(u)=\int_\mathbb Rg(y)e(-uy)\mathrm dy$ for its Fourier transform, where $e(y)=e^{2\pi iy}$, and we say that $g$ is \emph{band-limited} if $\hat g$ is compactly supported.

Following Rudnick--Sarnak, define the form factor as
\begin{equation}\label{eq:ff}
F_{f,1}(\alpha,T)={2\pi\over\|f\|_{L^2}^2T\log T}\sum_{\gamma,\gamma'}f\left(\frac\gamma T\right)\overline f\left(\gamma'\over T\right)T^{i\alpha(\gamma-\gamma')},
\end{equation}
where $f$ is a nonzero band-limited Schwartz function and $\gamma,\gamma'$ run over the ordinates of all nontrivial zeros. Since their focus was on the correlation statistic rather than on the form factor, Rudnick--Sarnak did not formulate an analog of the strong pair correlation conjecture in their work.

For our purpose, a natural candidate for the strong pair correlation conjecture is thus the pointwise limit $F_{f,1}(\alpha,T)\to 1$, locally uniformly for $\alpha\ge 1$. Nevertheless, based on our understanding of this form factor in $\alpha\in[0,1)$, we should not expect such a limit for $\alpha\ge 1$:

\begin{theorem}\label{thm:ff-divergence}
Let $f\ne 0$ be a band-limited Schwartz function. For fixed $\alpha\in(0,1)$, one has
\begin{equation*}
\limsup_{T\to+\infty}F_{f,1}(\alpha,T)=+\infty.
\end{equation*}
\end{theorem}

The sharp cutoff version $f=\mathbf 1_{[0,1]}$ of this statement was known from the work of Gonek~\cite{GonekExplicitFormula1993}.

We therefore introduce extra smoothing in the difference $\gamma-\gamma'$. For a band-limited Schwartz function $\phi$ with $\phi(0)\ne 0$, define
\begin{equation}\label{eq:ffp}
F_{f,\phi}(\alpha,T)={K_{f,\phi}(\alpha,T)\over\mathcal N_{f,\phi}(T)},
\end{equation}
where
\begin{equation}\label{eq:ffp-unnormalized}
K_{f,\phi}(\alpha,T)=\sum_{\gamma,\gamma'}f\left(\frac\gamma T\right)\overline f\left(\gamma'\over T\right)T^{i\alpha(\gamma-\gamma')}\phi(\gamma-\gamma')
\end{equation}
is the unnormalized form factor, and
\begin{equation*}
\mathcal N_{f,\phi}(T)=\left({T\over2\pi}\log T\right)\|f\|_{L^2}^2\phi(0)
\end{equation*}
is the normalization coefficient. The form factor \eqref{eq:ff} is the case $\phi=1$ of \eqref{eq:ffp}. Writing $\phi(y)=\int_\mathbb R\hat\phi(u)e(uy)\mathrm du$, one has
\begin{equation*}
K_{f,\phi}(\alpha,T)=\int_\mathbb R\hat\phi(u)K_{f,1}\left(\alpha+{2\pi u\over\log T},T\right)\mathrm du,
\end{equation*}
so $F_{f,\phi}$ is a smoothing of the \emph{genuine} form factor $F_{f,1}$ with respect to $\alpha$. Throughout, $f$ is a nonzero band-limited Schwartz function and $\phi$ is a band-limited Schwartz function with $\phi(0)\ne 0$. Statements, hypotheses, and conjectures involving weights are understood to hold for all admissible weights, namely such $f,\phi$ and all $W,\Phi,\Psi\in C_c^\infty((0,+\infty))$. All implied constants may depend on the weights and on any other fixed test functions, and we do not indicate this dependence.

Weights on $\gamma-\gamma'$ other than $w$ have been considered in the past. Bui--Keating--Smith (2016)~\cite{BuiKeatingSmithSelbergClass2016} studied the Goldston--Montgomery correspondence for Selberg class $L$-functions using the Gaussian weight $e^{-u^2}$ in place of $w$. Languasco--Perelli--Zaccagnini (2017)~\cite{LanguascoPerelliZaccagniniExtended2017} studied the form factor weighted by $w_\tau(u)=4/(4+\tau^2u^2)$ for varying $\tau$.

Since the ordinates $\gamma$ are symmetric about $0$, the behavior of $F_{f,\phi}$ for $\alpha<0$ reduces to that for $\alpha>0$. Indeed, write $f_-(y)=f(-y)$ and $\phi_-(v)=\phi(-v)$. Then $f_-,\phi_-$ satisfy the same conditions, with $\|f_-\|_{L^2}=\|f\|_{L^2}$ and $\phi_-(0)=\phi(0)$, so $\mathcal N_{f_-,\phi_-}=\mathcal N_{f,\phi}$. Moreover, replacing $(\gamma,\gamma')$ by $(-\gamma,-\gamma')$ in \eqref{eq:ffp-unnormalized} gives
\begin{equation}\label{eq:ffp-symmetry}
F_{f,\phi}(-\alpha,T)=F_{f_-,\phi_-}(\alpha,T).
\end{equation}
In particular, if $f$ and $\phi$ are even, then $F_{f,\phi}(\cdot,T)$ is even.

In contrast to \autoref{thm:ff-divergence}, we do have an analog of Montgomery's pointwise result \eqref{eq:montgomery-ramp} for $F_{f,\phi}$:

\begin{theorem}\label{thm:ffp-ramp}
Let $f,\phi$ be band-limited Schwartz functions with $f\ne 0$ and $\phi(0)\ne 0$. Then one has
\begin{equation*}
F_{f,\phi}(\alpha,T)=\Delta_{f,\phi}(\alpha,T)+\alpha+O\left(T^{-2\alpha}+{1\over\log T}\right)
\end{equation*}
uniformly for $T\ge 2$ and $\alpha\in[0,1]$, where $\Delta_{f,\phi}(\alpha,T)$ is an explicit function, given in \autoref{lem:Delta-properties}, that behaves like the Dirac delta $\delta_0(\alpha)$ as $T\to+\infty$.
\end{theorem}

Compared to Montgomery's theorem, the range in \autoref{thm:ffp-ramp} includes the endpoint $\alpha=1$. For $F(\alpha,T)$, Montgomery~\cite[p.~181]{MontgomeryPairCorrelation1973} remarked that ``with more effort we could show that [\eqref{eq:montgomery-ramp}] holds uniformly throughout $0\le\alpha\le1$,'' and Goldston~\cite[Lemma~B]{GoldstonThesis1981} later carried this out.

For a set $\Omega\subset\mathbb R$, we say that functions \emph{converge in the sense of distributions on $\Omega$} if their integrals against every $\eta\in C_c^\infty(\mathbb R)$ with $\operatorname{supp}\eta\subset\Omega$ converge to the value of the limiting distribution at $\eta$. Combining \autoref{thm:ffp-ramp} with \eqref{eq:ffp-symmetry}, we obtain:

\begin{corollary}\label{cor:ffp-delta}
Let $f,\phi$ be band-limited Schwartz functions with $f\ne 0$ and $\phi(0)\ne 0$. Then $\lim_{T\to+\infty}F_{f,\phi}(\alpha,T)=\delta_0(\alpha)+|\alpha|$ in the sense of distributions on $[-1,1]$.
\end{corollary}

With these in mind, we state the strong pair correlation conjecture in our setting:

\begin{conjecture}\label{conj:pcc-strong}
Locally uniformly for $\alpha\ge 1$, one has $\lim_{T\to+\infty}F_{f,\phi}(\alpha,T)=1$.
\end{conjecture}

Just as Montgomery's original strong pair correlation conjecture for $F(\alpha,T)$ implies the ordinary one, we have:

\begin{corollary}\label{cor:pcc-weak}
Let $B\ge 1$, and assume that $\lim_{T\to+\infty}F_{f,\phi}(\alpha,T)=1$ uniformly for $\alpha\in[1,B]$. Then
\begin{equation}\label{eq:ff-limit}
\lim_{T\to+\infty}F_{f,1}(\alpha,T)=\delta_0(\alpha)+\min(|\alpha|,1)
\end{equation}
in the sense of distributions on $[-B,B]$. More precisely, \eqref{eq:pc-limit} holds for every $g\in\mathcal S(\mathbb R)$ with $\operatorname{supp}\hat g\subset[-B,B]$. In particular, under \autoref{conj:pcc-strong}, \eqref{eq:ff-limit} holds in the sense of distributions on $\mathbb R$, and \eqref{eq:pc-limit} holds for every band-limited $g\in\mathcal S(\mathbb R)$.
\end{corollary}

\subsection{Variance of primes in short intervals}\label{sec:variance}

To establish an analog of \eqref{eq:gm-vM} in our setting, observe that
\begin{equation*}
u\in[x,e^\delta x]\iff1\le\left(\frac ux\right)^{1/\delta}\le e,
\end{equation*}
so for $W\in C_c^\infty((0,+\infty))$ with Mellin transform $\widetilde W(s)=\int_0^{+\infty}W(u)u^{s-1}\mathrm du$, we define the smoothed analog of $\psi(e^\delta x)-\psi(x)-(e^\delta-1)x$ by
\begin{equation*}
E_W(x,\delta)=\sum_n\Lambda(n)W\left(\left(\frac nx\right)^{1/\delta}\right)-\delta x\widetilde W(\delta).
\end{equation*}
For $\Phi\in C_c^\infty((0,+\infty))$, we define the variance of $E_W$ by
\begin{equation*}
V_{\Phi,W}(X,\delta)=\int_0^{+\infty}\Phi\left(\frac xX\right)|E_W(x,\delta)|^2\mathrm dx.
\end{equation*}
In analogy with \eqref{eq:gm-vM}, one expects
\begin{equation}\label{eq:vM-asymp}
V_{\Phi,W}(X,\delta)=\kappa_{\Phi,W}\delta X^2\log\frac1\delta+o\left(\delta X^2\log\frac1\delta\right)
\end{equation}
as $X\to+\infty$ in suitable ranges of $\delta$, where
\begin{equation*}
\kappa_{\Phi,W}=\left(\int_0^{+\infty}{|W(u)|^2\over u}\mathrm du\right)\left(\int_0^{+\infty}u\Phi(u)\mathrm du\right).
\end{equation*}
Throughout, the weights $f,\phi$ of the form factor and $W,\Phi$ of the variance are related by $f(y)=\widetilde W(iy)$ and $\phi(v)=\widetilde\Phi(2+iv)$, that is,
\begin{equation}\label{eq:weight-mellin}
f(y)=\int_0^{+\infty}W(u)u^{iy-1}\mathrm du,\qquad\phi(v)=\int_0^{+\infty}u\Phi(u)u^{iv}\mathrm du,
\end{equation}
and by Mellin inversion,
\begin{equation*}
W(u)={1\over2\pi}\int_\mathbb Rf(y)u^{-iy}\mathrm dy,\qquad\Phi(u)={u^{-2}\over2\pi}\int_\mathbb R\phi(v)u^{-iv}\mathrm dv.
\end{equation*}
Setting $v=0$ in \eqref{eq:weight-mellin} gives
\begin{equation}\label{eq:weight-zero}
\phi(0)=\int_0^{+\infty}u\Phi(u)\mathrm du.
\end{equation}
Under these relations, $f$ is a nonzero band-limited Schwartz function if and only if $W\in C_c^\infty((0,+\infty))$ is nonzero. Moreover, by Plancherel's theorem for the Mellin transform,
\begin{equation*}
\|f\|_{L^2}^2=2\pi\int_0^{+\infty}{|W(u)|^2\over u}\mathrm du,
\end{equation*}
so that, by \eqref{eq:weight-zero},
\begin{equation}\label{eq:normalization-weights}
\kappa_{\Phi,W}={\|f\|_{L^2}^2\phi(0)\over2\pi},\qquad\text{i.e.,}\qquad\mathcal N_{f,\phi}(T)=\kappa_{\Phi,W}T\log T.
\end{equation}
When the variance is related to the form factor, we impose $W\ne 0$ and $\int_0^{+\infty}u\Phi(u)\mathrm du\ne 0$, which correspond to $f\ne 0$ and $\phi(0)\ne 0$ and ensure that $\kappa_{\Phi,W}\ne 0$. Since $V_{\Phi,W}$ and $\kappa_{\Phi,W}$ are linear in $\Phi$, this causes no loss of generality for \eqref{eq:vM-asymp}.

The form factor is related to this variance as follows:

\begin{theorem}\label{thm:ffp-variance}
Let $f,\phi$ be band-limited Schwartz functions with $f\ne 0$ and $\phi(0)\ne 0$. Then, uniformly for $T\ge 2$ and $\alpha\ge 0$, one has
\begin{equation*}
F_{f,\phi}(\alpha,T)={T^{1-2\alpha}V_{\Phi,W}(T^\alpha,T^{-1})\over\kappa_{\Phi,W}\log T}+\Delta_{f,\phi}(\alpha,T)+O\left(T^{-2\alpha}+{\log T\over\sqrt T}\right),
\end{equation*}
where $\Delta_{f,\phi}(\alpha,T)$ is the same function as in \autoref{thm:ffp-ramp}.
\end{theorem}

When $\alpha\ge1$, this simplifies into
\begin{equation}\label{eq:ffp-vM}
F_{f,\phi}(\alpha,T)={T^{1-2\alpha}V_{\Phi,W}(T^\alpha,T^{-1})\over\kappa_{\Phi,W}\log T}+O\left({\log T\over\sqrt T}\right).
\end{equation}
As a consequence, we obtain an analog of the Goldston--Montgomery equivalence between the form factor and the variance of primes:

\begin{corollary}\label{cor:correspondence}
Let $B\ge 1$. Then the following are equivalent:
\begin{enumerate}
\item $\lim_{T\to+\infty}F_{f,\phi}(\alpha,T)=1$ uniformly for $\alpha\in[1,B]$.
\item \eqref{eq:vM-asymp} holds as $X\to+\infty$, uniformly for $X^{-1}\le\delta\le X^{-1/B}$.
\end{enumerate}
In particular, \autoref{conj:pcc-strong} is equivalent to \eqref{eq:vM-asymp} holding uniformly for $X^{-1}\le\delta\le X^{-\varepsilon}$ for every $\varepsilon\in(0,1]$.
\end{corollary}

As with \eqref{eq:hooley-form-factor} in the setting of arithmetic progressions, the relation \eqref{eq:ffp-vM} shows that the form factor $F_{f,\phi}$ and the variance $V_{\Phi,W}$ are essentially the same object for $\alpha\ge1$. Hence, \autoref{cor:correspondence} follows directly. Moreover, the explicit error term in \eqref{eq:ffp-vM} allows lower-order terms in the asymptotic expansion of either quantity to be transferred directly to the other. The lower-order terms in the Goldston--Montgomery correspondence have been investigated by Chan~\cite{ChanMorePrecise2003} and Languasco--Perelli--Zaccagnini~\cite{LanguascoPerelliZaccagniniExplicit2012} by extending the Tauberian arguments of Goldston--Montgomery. We leave the investigation of such lower-order terms in our formulation to future work.

The analog of \eqref{eq:gm-vA} in our setting is defined by
\begin{equation*}
D_W(x,h)=E_W(x,hx^{-1}),\qquad U_{\Psi,W}(X,H)=\int_0^{+\infty}\Psi\left(\frac xX\right)|D_W(x,H)|^2\mathrm dx,
\end{equation*}
where $\Psi\in C_c^\infty((0,+\infty))$. The expected asymptotic is
\begin{equation}\label{eq:vA-asymp}
U_{\Psi,W}(X,H)=\lambda_{\Psi,W}HX\log\frac XH+o\left(HX\log\frac XH\right),
\end{equation}
where
\begin{equation*}
\lambda_{\Psi,W}=\left(\int_0^{+\infty}{|W(u)|^2\over u}\mathrm du\right)\left(\int_0^{+\infty}\Psi(u)\mathrm du\right).
\end{equation*}
Adapting the argument of Goldston--Montgomery to our smoothed setting, we also prove the analog of their (ii)$\iff$(iii).

\begin{theorem}\label{thm:A-correspondence}
Let $B\ge 1$. Then the following are equivalent as $X\to+\infty$:
\begin{enumerate}
\item \eqref{eq:vM-asymp} holds uniformly for $X^{-1}\le\delta\le X^{-1/B}$.
\item \eqref{eq:vA-asymp} holds uniformly for $1\le H\le X^{1-\frac1B}$.
\end{enumerate}
\end{theorem}

\subsection{Application}\label{sec:application}

As an application of our results, we show that a strong form of the Hardy--Littlewood twin prime conjecture~\cite{HardyLittlewoodPartitioIII1923} partially confirms \autoref{conj:pcc-strong}. Write
\begin{equation*}
\mathfrak S(h)=
\begin{cases}
2\prod_{p>2}\left(1-{1\over(p-1)^2}\right)\prod_{\substack{p\mid h\\ p>2}}{p-1\over p-2}, & h\text{ even}, \\
0, & h\text{ odd}
\end{cases}
\end{equation*}
for the singular series.

\begin{corollary}\label{cor:HL-pcc}
Suppose that for every $\varepsilon>0$, one has
\begin{equation}\label{eq:HL-sqrt}
\sum_{n\le x}\Lambda(n)\Lambda(n+h)=\mathfrak S(h)x+O_\varepsilon\left(x^{\frac12+\varepsilon}\right)
\end{equation}
uniformly for $1\le h\le x^{1/2}$. Then, locally uniformly for $\alpha\in[1,2)$, one has $\lim_{T\to+\infty}F_{f,\phi}(\alpha,T)=1$. In particular, \eqref{eq:pc-limit} holds for every $g\in\mathcal S(\mathbb R)$ with $\operatorname{supp}\hat g\subset(-2,2)$.
\end{corollary}

Montgomery~\cite[p.~190]{MontgomeryPairCorrelation1973} observed that a strong form of the Hardy--Littlewood twin prime conjecture should imply the plateau for $1\le\alpha<2$. This implication has been established in two ways. Goldston--Gonek~\cite[Example~4]{GoldstonGonekLongDirichlet1998} computed $F(\alpha,T)$ directly, which required technical mean value theorems for Dirichlet polynomials longer than the range of integration. Montgomery--Soundararajan~\cite[Theorem~3]{MontgomerySoundararajanShortIntervals2004} instead computed the variance in \eqref{eq:gm-vA} by expanding it into correlations of primes, from which the plateau follows by the Tauberian arguments of Goldston--Montgomery. Our approach requires neither the mean value theorems nor a Tauberian argument. We evaluate $V_{\Phi,W}$ by the same kind of prime-side expansion as Montgomery--Soundararajan, and \autoref{thm:ffp-variance} converts the result into the form factor with explicit error terms. Thus, the proof of \autoref{cor:HL-pcc} establishes the plateau for $F_{f,\phi}$ and \eqref{eq:vM-asymp} simultaneously, and \autoref{thm:A-correspondence} then gives \eqref{eq:vA-asymp}. The second assertion of \autoref{cor:HL-pcc} gives the pair correlation conjecture for all test functions $g$ with $\operatorname{supp}\hat g\subset(-2,2)$.

\subsection{Organization}\label{sec:organization}

In \autoref{sec:lemmata}, we collect technical devices needed by the proofs. Each of the remaining sections proves the results named in its title. We prove \autoref{thm:ffp-variance} before \autoref{thm:ffp-ramp}, since the latter is deduced from the former.

\section*{Acknowledgments}

In August 2026, during a conversation at the Qiuzhen International Mathematics Conference, Zeev Rudnick posed the question whether the Tauberian arguments in the proof of the Goldston--Montgomery correspondence can be removed. On the plane flight to the International Conference on Analytic Number Theory and Automorphic Representations in Sanya, China during December 2026, the author performed some heuristic calculations and realized this is possible by introducing suitable smoothing. Subsequently, these heuristic observations were made into rigorous arguments during the conference. The author thanks Youness Lamzouri for helpful conversations at the conveniently placed blackboard in the billiard hall of TSIMF.

\section*{AI disclosure}

Claude Opus 5.5 and GPT 6.2 were used to assist with checking mathematical derivations and revising the exposition. The mathematical ideas originate from the human author.

\section{Technical lemmata}\label{sec:lemmata}

Throughout this section and the rest of the paper, we write $s=\sigma+it$ with $\sigma,t\in\mathbb R$, $\varepsilon$ denotes a sufficiently small positive number, and implied constants may depend on $\varepsilon$.

\subsection{Properties of \texorpdfstring{$\zeta(s)$}{zeta(s)}}\label{sec:zeta}

\begin{lemma}\label{lem:zeta-logderiv}
Uniformly for $-3\le\sigma\le-1$ and $t\in\mathbb R$, one has
\begin{equation}\label{eq:zeta-logderiv}
-{\zeta'\over\zeta}(s)=\log(2+|t|)-{1\over s+2}+O(1).
\end{equation}
\end{lemma}

\begin{proof}
Since $\zeta(s)$ has a simple zero at $s=-2$ and no other zeros in $-3\le\sigma\le-1$, the function $-{\zeta'\over\zeta}(s)+{1\over s+2}$ is bounded for $|t|\le 2$. It therefore suffices to prove $-{\zeta'\over\zeta}(s)=\log(2+|t|)+O(1)$ for $|t|\ge 2$, where ${1\over s+2}=O(1)$. By the functional equation, one has
\begin{equation*}
-{\zeta'\over\zeta}(s)={\Gamma'\over\Gamma}(1-s)-\log2\pi-\frac\pi2\cot\left(\pi s\over2\right)+{\zeta'\over\zeta}(1-s),
\end{equation*}
where the last term is $O(1)$, since $\Re(1-s)\ge 2$. By Stirling's formula, one has
\begin{equation*}
{\Gamma'\over\Gamma}(z)=\log z+O\left({1\over|z|}\right)
\end{equation*}
for $\Re(z)\ge 1$. Setting $z=1-s$, one has
\begin{equation*}
{\Gamma'\over\Gamma}(1-s)=\log|1-s|+O(1)=\log(2+|t|)+O(1).
\end{equation*}
Moreover, using $\cot(\pi s/2)=i(e^{i\pi s}+1)/(e^{i\pi s}-1)$, one has $\cot(\pi s/2)=O(1)$ for $|t|\ge 2$. This proves \eqref{eq:zeta-logderiv}.
\end{proof}

Next, we record some results on the zeros of $\zeta(s)$. For $T\ge 1$, let $N(T)$ be the number of zeros $\frac12+i\gamma$ of $\zeta(s)$ with $0<\gamma\le T$. We use the classical estimate
\begin{equation}\label{eq:interval-zero-count}
N(T+1)-N(T)=O(\log 2T),
\end{equation}
whose proof can be found in~\cite[\S9.2]{TitchmarshZeta1986}.

\begin{lemma}\label{lem:zero-sum}
Uniformly for $T\ge 1$, one has
\begin{equation*}
\sum_{\gamma,\gamma'}\min\left(1,{T^2\over\gamma^2}\right)\min\left(1,{1\over|\gamma-\gamma'|^2}\right)\ll T(\log 2T)^2.
\end{equation*}
\end{lemma}

\begin{proof}
Using \eqref{eq:interval-zero-count}, one has for $t\ge 2$ that
\begin{align*}
\sum_\gamma\min\left(1,{1\over|t-\gamma|^2}\right)
&\le\sum_{\substack{\gamma\\ |\gamma-t|\le 1}}1+\sum_{k\ge 1}\sum_{\substack{\gamma\\ k<|\gamma-t|\le k+1}}{1\over k^2} \\
&\ll\log t+\sum_{k\ge 1}{\log(k+t)\over k^2} \\
&\le\log t+\sum_{k\le t}{\log(2t)\over k^2}+\sum_{k>t}{\log(2k)\over k^2}=O(\log t),
\end{align*}
so, again by \eqref{eq:interval-zero-count}, the original sum is
\begin{equation*}
\ll\sum_{\substack{\gamma\\ |\gamma|\le T}}\log|\gamma|+T^2\sum_{\substack{\gamma\\ |\gamma|>T}}{\log|\gamma|\over\gamma^2}\ll T(\log 2T)^2.\qedhere
\end{equation*}
\end{proof}

\subsection{The explicit formula}\label{sec:explicit-formula}

\begin{lemma}\label{lem:explicit-formula}
Let $W\in C_c^\infty((0,+\infty))$. Then, uniformly for $\delta\in(0,1]$ and $x>0$, one has
\begin{equation}\label{eq:EF}
E_W(x,\delta)=-\delta x^{\frac12}\sum_\gamma\widetilde W(i\delta\gamma)x^{i\gamma}+A_W(x,\delta)+O\left(\delta x^{\frac12}\log\frac2\delta\right),
\end{equation}
where
\begin{equation*}
A_W(x,\delta)={\delta\over2\pi i}\int_{(-1)}x^s\widetilde W(\delta s)\left[-{\zeta'\over\zeta}(s)\right]\mathrm ds.
\end{equation*}
\end{lemma}

\begin{proof}
By contour integration, one has for every $x>0$ that
\begin{equation}\label{eq:EW-expansion}
E_W(x,\delta)=-\delta\sum_\rho\widetilde W(\delta\rho)x^\rho+A_W(x,\delta).
\end{equation}
It follows from the rapid decay of $\widetilde W'$ that
\begin{equation*}
\sum_\gamma\left|\widetilde W\left(\frac\delta2+i\delta\gamma\right)-\widetilde W(i\delta\gamma)\right|\ll\delta\sum_\gamma\min\left(1,{1\over\delta^2\gamma^2}\right)\ll\log\frac2\delta,
\end{equation*}
so replacing $\widetilde W(\delta\rho)$ with $\widetilde W(i\delta\gamma)$ in \eqref{eq:EW-expansion} gives the error term in \eqref{eq:EF}.
\end{proof}

The term $A_W(x,\delta)$ is essentially $W(x^{-1/\delta})\log\frac1\delta$:

\begin{lemma}\label{lem:A-bounds}
Let $W\in C_c^\infty((0,+\infty))$, and let $\Psi\in C_c^\infty((0,+\infty))$ be nonnegative. Then, uniformly for $\delta\in(0,1]$ and $x,X\ge 1$, one has
\begin{equation}\label{eq:A-pointwise}
A_W(x,\delta)=W(x^{-1/\delta})\log\frac1\delta+O(x^{-2})
\end{equation}
and
\begin{equation}\label{eq:A-L2}
\int_0^{+\infty}\Psi\left(\frac xX\right)\left|A_W(x,\delta)-W(x^{-1/\delta})\log\frac1\delta\right|^2\mathrm dx\ll\delta X^{-3}.
\end{equation}
\end{lemma}

\begin{proof}
Put
\begin{equation*}
\mathcal I(x,\delta)={\delta\over2\pi i}\int_{(-3)}x^s\widetilde W(\delta s)\left(-{\zeta'\over\zeta}(s)-\log\frac1\delta\right)\mathrm ds.
\end{equation*}
Using the inversion formula $W(x^{-1/\delta})={\delta\over2\pi i}\int_{(-1)}x^s\widetilde W(\delta s)\mathrm ds$ and \autoref{lem:zeta-logderiv}, and moving the line of integration to $\sigma=-3$, we have
\begin{equation}\label{eq:A-shift}
\begin{aligned}
A_W(x,\delta)-W(x^{-1/\delta})\log\frac1\delta
&={\delta\over2\pi i}\int_{(-1)}x^s\widetilde W(\delta s)\left(-{\zeta'\over\zeta}(s)-\log\frac1\delta\right)\mathrm ds \\
&=-\delta\widetilde W(-2\delta)x^{-2}+\mathcal I(x,\delta).
\end{aligned}
\end{equation}
Here $\delta\widetilde W(-2\delta)x^{-2}=O(x^{-2})$. On the line $\sigma=-3$, one has $|s+2|\ge 1$, so \autoref{lem:zeta-logderiv} gives $-{\zeta'\over\zeta}(s)-\log\delta^{-1}=\log(\delta(2+|t|))+O(1)$. Taking absolute values and substituting $u=\delta t$ give
\begin{equation*}
\mathcal I(x,\delta)\ll x^{-3}\int_\mathbb R|\widetilde W(-3\delta+iu)|\left(|\log(2\delta+|u|)|+1\right)\mathrm du\ll x^{-3}\le x^{-2}.
\end{equation*}
This proves \eqref{eq:A-pointwise}. For \eqref{eq:A-L2}, by Plancherel's theorem, one has
\begin{align*}
\int_0^{+\infty}|\mathcal I(x,\delta)|^2x^5\mathrm dx
&={\delta^2\over2\pi}\int_\mathbb R|\widetilde W(\delta s)|^2\left|{\zeta'\over\zeta}(s)+\log\frac1\delta\right|^2\mathrm dt \\
&\ll\delta\int_\mathbb R|\widetilde W(-3\delta+iu)|^2\left(|\log(2\delta+|u|)|+1\right)^2\mathrm du\ll\delta,
\end{align*}
where $s=-3+it$. Since $x\asymp X$ on the support of $\Psi(x/X)$ and $\widetilde W(-2\delta)\ll 1$, it follows from \eqref{eq:A-shift} and $|\alpha+\beta|^2\le 2|\alpha|^2+2|\beta|^2$ that the left-hand side of \eqref{eq:A-L2} is
\begin{align*}
&\ll\delta^2\int_0^{+\infty}\Psi\left(\frac xX\right)x^{-4}\mathrm dx+X^{-5}\int_0^{+\infty}|\mathcal I(x,\delta)|^2x^5\mathrm dx \\
&\ll\delta^2X^{-3}+\delta X^{-5}\ll\delta X^{-3}.
\end{align*}
This proves \eqref{eq:A-L2}.
\end{proof}

\subsection{Test functions}\label{sec:test-functions}

\begin{lemma}\label{lem:J-properties}
Let $W,\Phi\in C_c^\infty((0,+\infty))$. For $0<\delta\le 1$, $y>0$, and $z\ge 0$, let
\begin{equation}\label{eq:J-def}
J_\delta(y,z)=y\int_0^{+\infty}\Phi(yv^{-\delta})\Re\left(W(v)\overline{W\left(v\left(1+{\delta z\over y}\right)^{1/\delta}\right)}\right){\mathrm dv\over v^{1+\delta}},
\end{equation}
and let
\begin{equation}\label{eq:J0-def}
J_0(y,z)=y\Phi(y)\int_0^{+\infty}\Re\left(W(v)\overline{W(ve^{z/y})}\right){\mathrm dv\over v}.
\end{equation}
Then $(\delta,y,z)\mapsto J_\delta(y,z)$ defines an element of $C^\infty([0,1]\times(0,+\infty)\times[0,+\infty))$ such that $\bigcup_{\delta\in[0,1]}\operatorname{supp}J_\delta$ is contained in a compact subset of $(0,+\infty)\times[0,+\infty)$.
\end{lemma}

\begin{proof}
For smoothness, it suffices to establish the smoothness of
\begin{equation*}
\delta\mapsto
\begin{cases}
\left(1+{\delta z\over y}\right)^{1/\delta}, & \delta\in(0,1], \\
e^{z/y}, & \delta=0
\end{cases}
\end{equation*}
for fixed $y>0$ and $z\ge 0$. This is clearly true for $z=0$. When $z>0$, the smoothness for $\delta$ away from zero is straightforward, and that for $\delta$ close to zero follows from the power series representation of $\log(1+w)$.

For the support, let $\operatorname{supp}W\subset[c,d]$ and $\operatorname{supp}\Phi\subset[a,b]$ for some $a,b,c,d>0$, and let $\delta\in(0,1]$. Then $J_\delta(y,z)=0$ unless there exists $v$ such that $v\in[c,d]$, $yv^{-\delta}\in[a,b]$, and $v(1+\delta z/y)^{1/\delta}\in[c,d]$. The first two conditions give $y\in[ac^\delta,bd^\delta]\subset[a\min(1,c),b\max(1,d)]$. By Bernoulli's inequality, one has $(1+\delta z/y)^{1/\delta}\ge 1+z/y$, so the last condition gives $1+z/y\le d/c$. Hence, $z\le(d/c-1)y$. Therefore, the support of $J_\delta$ lies in the compact set $[y_1,y_2]\times[0,(d/c-1)y_2]$, where $y_1=a\min(1,c)$ and $y_2=b\max(1,d)$. Since $J_0$ is the pointwise limit of $J_\delta$ as $\delta\to 0^+$, the same holds for $\delta=0$.
\end{proof}

\begin{lemma}\label{lem:Ih-properties}
Let $W,\Phi\in C_c^\infty((0,+\infty))$. For $0<\delta\le 1$, $X\ge 1$, $h\ge 0$, and $t>0$, let
\begin{equation}\label{eq:Ih-def}
I_h(t;X,\delta)=\int_0^{+\infty}\Phi\left(\frac xX\right)\Re\left(W\left(\left(\frac tx\right)^{1/\delta}\right)\overline{W\left(\left({t+h\over x}\right)^{1/\delta}\right)}\right)\mathrm dx.
\end{equation}
Then the following hold:
\begin{enumerate}
\item $I_h(t;X,\delta)=\delta XJ_\delta(t/X,h/(\delta X))$, where $J_\delta$ is as in \eqref{eq:J-def}.
\item $I_h(t;X,\delta)=0$ unless $t\asymp X$ and $h\ll\delta X$.
\item Uniformly for $0<\delta\le 1$, $X\ge 1$, $h\ge 0$, and $t>0$, one has
\begin{equation*}
I_h(t;X,\delta)\ll\delta X,\qquad\partial_tI_h(t;X,\delta)\ll\delta.
\end{equation*}
\item One has
\begin{equation*}
2\int_0^{+\infty}\int_0^{+\infty}I_h(t;X,\delta)\mathrm dt\mathrm dh=\delta^2|\widetilde W(\delta)|^2\int_0^{+\infty}\Phi\left(\frac xX\right)x^2\mathrm dx.
\end{equation*}
\end{enumerate}
\end{lemma}

\begin{proof}
Substituting $x=tv^{-\delta}$, one has
\begin{align*}
I_h(t;X,\delta)
&=\delta t\int_0^{+\infty}\Phi\left(tv^{-\delta}\over X\right)\Re\left(W(v)\overline{W\left(v\left(1+\frac ht\right)^{1/\delta}\right)}\right){\mathrm dv\over v^{1+\delta}} \\
&=\delta X\left(\frac tX\right)\int_0^{+\infty}\Phi\left(tv^{-\delta}\over X\right)\Re\left(W(v)\overline{W\left(v\left(1+{\delta(h/\delta X)\over t/X}\right)^{1/\delta}\right)}\right){\mathrm dv\over v^{1+\delta}} \\
&=\delta XJ_\delta\left(\frac tX,{h\over\delta X}\right).
\end{align*}
By \autoref{lem:J-properties}, one has $J_\delta(y,z)=0$ unless $y\asymp 1$ and $z\ll 1$, with implied constants independent of $\delta\in[0,1]$, so $I_h(t;X,\delta)$ vanishes unless $t/X\asymp 1$ and $h/(\delta X)\ll 1$. Moreover, $J$ and $\partial_yJ$ are continuous and vanish unless $y\asymp 1$ and $z\ll 1$. Hence, they are bounded, so $I_h(t;X,\delta)\ll\delta X$ and
\begin{equation*}
\partial_tI_h(t;X,\delta)=\delta\,\partial_yJ_\delta\left(\frac tX,{h\over\delta X}\right)\ll\delta.
\end{equation*}

For (iv), the substitution $t=xu^\delta$ gives $\int_0^{+\infty}W((t/x)^{1/\delta})\mathrm dt=\delta x\widetilde W(\delta)$. Hence
\begin{equation*}
|\delta x\widetilde W(\delta)|^2=\int_0^{+\infty}\int_0^{+\infty}\Re\left(W\left(\left(\frac tx\right)^{1/\delta}\right)\overline{W\left(\left({t'\over x}\right)^{1/\delta}\right)}\right)\mathrm dt\mathrm dt'.
\end{equation*}
The integrand is symmetric in $t$ and $t'$, so the right-hand side is twice the integral over $t'>t$. Writing $t'=t+h$ with $h>0$ and integrating against $\Phi(x/X)\mathrm dx$ gives (iv).
\end{proof}

\begin{lemma}\label{lem:V-properties}
Let $W,\Phi\in C_c^\infty((0,+\infty))$. For $0\le\delta\le 1$ and $z\ge 0$, let
\begin{equation}\label{eq:V-def}
V_\delta(z)=\int_0^{+\infty}J_\delta(y,z)\mathrm dy,
\end{equation}
where $J_\delta$ is as in \eqref{eq:J-def} and \eqref{eq:J0-def}. In particular,
\begin{equation*}
V_0(z)=\int_0^{+\infty}\int_0^{+\infty}y\Phi(y)\Re\left(W(v)\overline{W(ve^{z/y})}\right){\mathrm dv\over v}\mathrm dy.
\end{equation*}
Then the following hold:
\begin{enumerate}
\item $(\delta,z)\mapsto V_\delta(z)$ defines an element of $C^\infty([0,1]\times[0,+\infty))$ such that $\bigcup_{\delta\in[0,1]}\operatorname{supp}V_\delta$ is bounded.
\item $V_\delta(z)=V_0(z)+O(\delta)$ uniformly for $0<\delta\le 1$ and $z\ge 0$.
\item With $I_h$ as in \eqref{eq:Ih-def}, one has
\begin{equation*}
\int_0^{+\infty}I_h(t;X,\delta)\mathrm dt=\delta X^2V_\delta\left({h\over\delta X}\right)
\end{equation*}
for $0<\delta\le 1$, $X\ge 1$, and $h\ge 0$.
\end{enumerate}
\end{lemma}

\begin{proof}
By \autoref{lem:J-properties}, $(\delta,y,z)\mapsto J_\delta(y,z)$ is smooth, and $J_\delta(y,z)=0$ unless $y\asymp 1$ and $z\ll 1$, with implied constants independent of $\delta\in[0,1]$. Hence, $V$ is smooth on $[0,1]\times[0,+\infty)$, and $V_\delta(z)=0$ unless $z\ll 1$, again independently of $\delta$. This proves (i). Since $\partial_\delta V_\delta$ is uniformly bounded, (ii) follows. Finally, (iii) follows from $I_h(t;X,\delta)=\delta XJ_\delta(t/X,h/(\delta X))$ in \autoref{lem:Ih-properties}(i) by substituting $t=Xy$.
\end{proof}

\subsection{Sums over arithmetic functions}\label{sec:arithmetic-sums}

\begin{lemma}\label{lem:variance-expansion}
Let $W,\Phi\in C_c^\infty((0,+\infty))$, and let $I_h$ and $V_\delta$ be as in \eqref{eq:Ih-def} and \eqref{eq:V-def}. For $\delta\in(0,1]$ and $X\ge 1$, put
\begin{align*}
\Sigma_1&=2\sum_{h\ge 1}\sum_m\Lambda(m)\Lambda(m+h)I_h(m;X,\delta), \\
\Sigma_2&=2\delta^2X^3\int_0^{+\infty}V_\delta(z)\mathrm dz.
\end{align*}
Then, uniformly for $\delta\in(0,1]$ and $X\ge 1$, one has
\begin{equation}\label{eq:variance-expansion}
V_{\Phi,W}(X,\delta)=\kappa_{\Phi,W}\delta X^2\log X+\Sigma_1-\Sigma_2+O\left(\delta X^2+\delta^2X^{\frac52}\right).
\end{equation}
\end{lemma}

\begin{proof}
Both sides of \eqref{eq:variance-expansion} are linear in $\Phi$, so we may assume that $\Phi$ is real-valued. Opening the square and writing $n=m+h$ in the cross terms of the sum over $n$, one has
\begin{align*}
|E_W(x,\delta)|^2
&=\sum_n\Lambda(n)^2\left|W\left(\left(\frac nx\right)^{1/\delta}\right)\right|^2 \\
&\qquad+2\sum_{h\ge 1}\sum_m\Lambda(m)\Lambda(m+h)\Re\left(W\left(\left(\frac mx\right)^{1/\delta}\right)\overline{W\left(\left({m+h\over x}\right)^{1/\delta}\right)}\right) \\
&\qquad-2\delta x\Re\left(\overline{\widetilde W(\delta)}\sum_n\Lambda(n)W\left(\left(\frac nx\right)^{1/\delta}\right)\right)+\delta^2x^2|\widetilde W(\delta)|^2.
\end{align*}
Integrating against $\Phi(x/X)$, the first two terms give $\sum_n\Lambda(n)^2I_0(n;X,\delta)$ and $\Sigma_1$ by \eqref{eq:Ih-def}, so $V_{\Phi,W}(X,\delta)$ is the sum of these two terms and
\begin{equation}\label{eq:variance-mean-terms}
\begin{aligned}
&-2\delta\int_0^{+\infty}\Phi\left(\frac xX\right)x\Re\left(\overline{\widetilde W(\delta)}\sum_n\Lambda(n)W\left(\left(\frac nx\right)^{1/\delta}\right)\right)\mathrm dx \\
&\qquad+\delta^2|\widetilde W(\delta)|^2\int_0^{+\infty}\Phi\left(\frac xX\right)x^2\mathrm dx.
\end{aligned}
\end{equation}
By \autoref{lem:Ih-properties}(iv), \autoref{lem:V-properties}(iii), and the substitution $h=\delta Xz$, one has
\begin{equation}\label{eq:Sigma2-identity}
\delta^2|\widetilde W(\delta)|^2\int_0^{+\infty}\Phi\left(\frac xX\right)x^2\mathrm dx=2\int_0^{+\infty}\int_0^{+\infty}I_h(t;X,\delta)\mathrm dt\mathrm dh=\Sigma_2.
\end{equation}
Since $\Phi$ is real-valued and $\sum_n\Lambda(n)W((n/x)^{1/\delta})=E_W(x,\delta)+\delta x\widetilde W(\delta)$, this identity gives
\begin{equation}\label{eq:cross-term}
\begin{aligned}
&-2\delta\int_0^{+\infty}\Phi\left(\frac xX\right)x\Re\left(\overline{\widetilde W(\delta)}\sum_n\Lambda(n)W\left(\left(\frac nx\right)^{1/\delta}\right)\right)\mathrm dx \\
&\qquad=-2\delta\Re\left(\overline{\widetilde W(\delta)}\int_0^{+\infty}\Phi\left(\frac xX\right)x\left(E_W(x,\delta)+\delta x\widetilde W(\delta)\right)\mathrm dx\right) \\
&\qquad=-2\Sigma_2-2\delta\Re\left(\overline{\widetilde W(\delta)}\int_0^{+\infty}\Phi\left(\frac xX\right)xE_W(x,\delta)\mathrm dx\right).
\end{aligned}
\end{equation}
By \eqref{eq:EW-expansion}, one has
\begin{align*}
\int_0^{+\infty}\Phi\left(\frac xX\right)xE_W(x,\delta)\mathrm dx
&=-\delta\sum_\rho\widetilde W(\delta\rho)\widetilde\Phi(2+\rho)X^{2+\rho} \\
&\qquad+{\delta\over2\pi i}\int_{(-1)}\widetilde W(\delta s)\widetilde\Phi(2+s)X^{2+s}\left[-{\zeta'\over\zeta}(s)\right]\mathrm ds.
\end{align*}
By the uniform boundedness of $\widetilde W(\delta s)$ for $-1\le\sigma\le 1$ and $\delta\in[0,1]$, the decay of $\widetilde\Phi$, and \autoref{lem:zeta-logderiv}, this gives
\begin{equation*}
\int_0^{+\infty}\Phi\left(\frac xX\right)xE_W(x,\delta)\mathrm dx\ll\delta X^{\frac52}\sum_\gamma\left|\widetilde\Phi\left(\frac52+i\gamma\right)\right|+\delta X\ll\delta X^{\frac52}.
\end{equation*}
Inserting this bound and $\widetilde W(\delta)\ll 1$ into \eqref{eq:cross-term} and adding \eqref{eq:Sigma2-identity}, the sum \eqref{eq:variance-mean-terms} equals $-\Sigma_2+O(\delta^2X^{5/2})$, so
\begin{equation}\label{eq:variance-reduced}
V_{\Phi,W}(X,\delta)=\sum_n\Lambda(n)^2I_0(n;X,\delta)+\Sigma_1-\Sigma_2+O\left(\delta^2X^{\frac52}\right).
\end{equation}

For the diagonal term, since $W$ is compactly supported in $(0,+\infty)$, substituting $x=nu^{-\delta}$ in \eqref{eq:Ih-def} with $h=0$ gives
\begin{align*}
I_0(n;X,\delta)
&=\delta n\int_0^{+\infty}\Phi\left(nu^{-\delta}\over X\right)|W(u)|^2{\mathrm du\over u^{1+\delta}} \\
&=\delta n\Phi\left(\frac nX\right)\int_0^{+\infty}{|W(u)|^2\over u}\mathrm du+O(\delta^2n)
\end{align*}
for $n\asymp X$, since $u^{-\delta}=1+O(\delta)$ on the support of $W$. For other $n$, the left-hand side vanishes. Since $\Lambda(n)^2=\Lambda(n)\log n$ unless $n$ is a prime power $p^k$ with $k\ge 2$, the prime number theorem and partial summation give
\begin{align*}
\sum_n\Lambda(n)^2n\Phi\left(\frac nX\right)
&=\sum_n\Lambda(n)n\log n\,\Phi\left(\frac nX\right)+O\left(X^{\frac32}(\log X)^2\right) \\
&=X^2\log X\int_0^{+\infty}u\Phi(u)\mathrm du+O(X^2),
\end{align*}
so
\begin{equation*}
\sum_n\Lambda(n)^2I_0(n;X,\delta)=\kappa_{\Phi,W}\delta X^2\log X+O\left(\delta X^2+\delta^2X^2\log X\right).
\end{equation*}
Substituting this into \eqref{eq:variance-reduced} and using $\delta^2X^2\log X\ll\delta^2X^{\frac52}$ gives \eqref{eq:variance-expansion}.
\end{proof}

The following is~\cite[Lemma~3.16]{LiuGoldbachRMT2026} with $q=1$.

\begin{lemma}\label{lem:singular-series}
Let $V\in C_c^\infty([0,+\infty))$, and let $\gamma_0$ denote Euler's constant. Then, uniformly for $Y\ge 1$, one has
\begin{equation*}
\begin{aligned}
\sum_{k\ge 1}\mathfrak S(k)V\left(\frac kY\right)
&=Y\int_0^{+\infty}V(t)\mathrm dt-{V(0)\over2}(\log Y+\gamma_0+\log 2\pi) \\
&\qquad+\frac12\int_0^{+\infty}(\log t)V'(t)\mathrm dt+O\left(Y^{-\frac12+\varepsilon}\right).
\end{aligned}
\end{equation*}
\end{lemma}

\subsection{Functional analysis}\label{sec:functional-analysis}

We assume and prove asymptotic formulas with error terms whose dependence on the test functions is not made explicit, but we sometimes need to invoke these formulas over a family of test functions. The resulting issue of uniformity can be overcome using tools from functional analysis.

\begin{lemma}\label{lem:multilinear-O}
Let $E_1,\dots,E_k$ be real Fr\'echet spaces, and let $L_n:E_1\times\cdots\times E_k\to\mathbb C$ $(n\in\mathbb N)$ be separately continuous real multilinear forms. If
\begin{equation*}
\sup_{n\in\mathbb N}|L_n(f_1,\dots,f_k)|<+\infty
\end{equation*}
for every $(f_1,\dots,f_k)\in E_1\times\cdots\times E_k$, then there exist continuous seminorms $\rho_1,\dots,\rho_k$ on $E_1,\dots,E_k$, respectively, such that
\begin{equation*}
|L_n(f_1,\dots,f_k)|\le\prod_{j=1}^k\rho_j(f_j)
\end{equation*}
for every $n\in\mathbb N$ and $(f_1,\dots,f_k)\in E_1\times\cdots\times E_k$.
\end{lemma}

\begin{proof}
We induct on $k$. The case $k=1$ follows from the classical Banach--Steinhaus theorem applied to $\Re L_n$ and $\Im L_n$. Let $k>1$, and assume the lemma for $(k-1)$-linear forms. For $1\le j<k$, fix an increasing sequence $(p_{j,\ell})_{\ell\in\mathbb N}$ of seminorms inducing the topology of $E_j$. For $\ell\in\mathbb N$, put
\begin{equation*}
\begin{aligned}
G_\ell=\Bigg\{g\in E_k:{}&|L_n(f_1,\dots,f_{k-1},g)|\le\ell\prod_{j=1}^{k-1}p_{j,\ell}(f_j) \\
&\forall n\in\mathbb N\quad\forall(f_1,\dots,f_{k-1})\in E_1\times\cdots\times E_{k-1}\Bigg\}.
\end{aligned}
\end{equation*}
Then each $G_\ell$ is closed by the continuity of $L_n$ in its last argument. By the inductive hypothesis, one has
\begin{equation*}
E_k=\bigcup_{\ell\in\mathbb N}G_\ell,
\end{equation*}
so it follows from the Baire category theorem that some $G_\ell$ has nonempty interior, i.e., there exist $g_0\in G_\ell$ and a neighborhood $U$ of the origin such that $g_0+U\subset G_\ell$.

By the linearity of $L_n$ in its last argument, $G_\ell$ is convex and symmetric, so $-g_0\in G_\ell$, and $\frac12U=\frac12(-g_0)+\frac12(g_0+U)\subset G_\ell$. Hence, there exists a continuous seminorm $p$ on $E_k$ such that $\{g:p(g)\le 1\}\subset\frac12U\subset G_\ell$. By homogeneity, one has
\begin{equation*}
|L_n(f_1,\dots,f_{k-1},g)|\le\ell\prod_{j=1}^{k-1}p_{j,\ell}(f_j)\cdot p(g)
\end{equation*}
for every $n\in\mathbb N$ and $(f_1,\dots,f_{k-1},g)\in E_1\times\cdots\times E_k$.
\end{proof}

\begin{lemma}\label{lem:multilinear-o}
If, in addition to the assumptions of \autoref{lem:multilinear-O}, one has $L_n\to 0$ pointwise, then the convergence is uniform on compact subsets of $E_1\times\cdots\times E_k$.
\end{lemma}

\begin{proof}
Let $A\subset E_1\times\cdots\times E_k$ be compact, and suppose that the convergence is not uniform on $A$. Then by compactness, there exist $\varepsilon>0$, $(f_{1,\ell},\dots,f_{k,\ell})\in A$, $(f_1,\dots,f_k)\in E_1\times\cdots\times E_k$, and a subsequence $(L_{n_\ell})$ such that $f_{j,\ell}\to f_j$ in $E_j$ for every $j$ and
\begin{equation*}
|L_{n_\ell}(f_{1,\ell},\dots,f_{k,\ell})|\ge\varepsilon
\end{equation*}
for every $\ell$. However, by \autoref{lem:multilinear-O}, one has as $\ell\to+\infty$ that
\begin{equation*}
L_{n_\ell}(f_{1,\ell},\dots,f_{k,\ell})=L_{n_\ell}(f_1,\dots,f_k)+o(1)=o(1),
\end{equation*}
a contradiction.
\end{proof}

We will also relate different notions of convergence. For an open set $U\subset\mathbb R$, let $L^1_{\mathrm{loc}}(U)$ denote the space of locally integrable functions on $U$.

\begin{lemma}\label{lem:distributional-to-uniform}
Let $U\subset\mathbb R$ be open, and let $f_n\in C^1(U)$ and $g_n\in L^1_{\mathrm{loc}}(U)$ with $g_n\ge 0$. Suppose that $f_n\to f$ and $g_n\to g$ in the sense of distributions on $U$ for some $f\in C(U)$ and $g\in L^1_{\mathrm{loc}}(U)$. If $|f_n'|\le g_n$ almost everywhere, then $f_n\to f$ locally uniformly in $U$.
\end{lemma}

\begin{proof}
We first establish $f_n\to f$ pointwise and then upgrade it to locally uniform convergence. Note that $g\ge 0$ almost everywhere, since $g_n\ge 0$ and $g_n\to g$ in the sense of distributions on $U$.

Choose $\chi\in C^\infty(\mathbb R)$ such that $\operatorname{supp}\chi\subset[-1,1]$, $\chi\ge 0$, and $\int\chi=1$, and choose $\theta\in C_c^\infty(\mathbb R)$ such that $\mathbf 1_{[-1,1]}\le\theta\le\mathbf 1_{[-2,2]}$. We first prove pointwise convergence. Fix $t\in U$, and for sufficiently small $\eta>0$, put
\begin{equation*}
\chi_{\eta,t}(u)=\frac1\eta\chi\left(u-t\over\eta\right),\qquad\theta_{\eta,t}(u)=\theta\left(u-t\over\eta\right).
\end{equation*}
Then one has
\begin{align*}
\left|\int\chi_{\eta,t}(u)[f_n(t)-f_n(u)]\mathrm du\right|
&\le\sup_{|u-t|\le\eta}|f_n(t)-f_n(u)|\le\sup_{|u-t|\le\eta}\int_{\min(u,t)}^{\max(u,t)}g_n(v)\mathrm dv \\
&\le\int_{t-\eta}^{t+\eta}g_n(v)\mathrm dv\le\int\theta_{\eta,t}(v)g_n(v)\mathrm dv.
\end{align*}
Since
\begin{equation*}
\begin{aligned}
f_n(t)-f(t)
&=\int\chi_{\eta,t}(u)[f_n(t)-f_n(u)]\mathrm du+\int\chi_{\eta,t}(u)[f_n(u)-f(u)]\mathrm du \\
&\qquad+\int\chi_{\eta,t}(u)[f(u)-f(t)]\mathrm du,
\end{aligned}
\end{equation*}
it follows that
\begin{equation*}
|f_n(t)-f(t)|\le\int\theta_{\eta,t}(v)g_n(v)\mathrm dv+\left|\int\chi_{\eta,t}(u)[f_n(u)-f(u)]\mathrm du\right|+\sup_{|u-t|\le\eta}|f(u)-f(t)|.
\end{equation*}
Letting $n\to+\infty$, one has
\begin{align*}
\limsup_{n\to+\infty}|f_n(t)-f(t)|
&\le\int\theta_{\eta,t}(v)g(v)\mathrm dv+\sup_{|u-t|\le\eta}|f(u)-f(t)| \\
&\le\int_{t-2\eta}^{t+2\eta}g(v)\mathrm dv+\sup_{|u-t|\le\eta}|f(u)-f(t)|.
\end{align*}
Letting $\eta\to 0$ gives $f_n(t)\to f(t)$.

For locally uniform convergence, since every compact subset of $U$ is covered by finitely many closed intervals contained in $U$, it suffices to consider a closed interval $K=[a,b]\subset U$. Choose $\eta_0>0$ such that $K'=[a-2\eta_0,b+2\eta_0]\subset U$, and put $G(y)=\int_{a-2\eta_0}^yg(v)\mathrm dv$ for $y\in K'$. Since $g$ is integrable on $K'$, $G$ is continuous on $K'$ by dominated convergence. For $0<\eta\le\eta_0$ and $t\in K$, one has
\begin{equation*}
\int_{t-2\eta}^{t+2\eta}g(v)\mathrm dv=|G(t+2\eta)-G(t-2\eta)|\le\sup_{\substack{u,v\in K'\\ |u-v|\le 4\eta}}|G(u)-G(v)|.
\end{equation*}
Put
\begin{equation*}
\omega(\eta)=\sup_{\substack{u,v\in K'\\ |u-v|\le\eta}}|f(u)-f(v)|+\sup_{\substack{u,v\in K'\\ |u-v|\le 4\eta}}|G(u)-G(v)|,
\end{equation*}
and choose $t_1,\dots,t_N\in K$ such that $K\subset\bigcup_{j=1}^N[t_j-\eta,t_j+\eta]$. For $t\in K$, choose $j$ with $|t-t_j|\le\eta$. Then
\begin{align*}
|f_n(t)-f(t)|
&\le|f_n(t)-f_n(t_j)|+|f_n(t_j)-f(t_j)|+|f(t_j)-f(t)| \\
&\le\max_{1\le k\le N}\int\theta_{\eta,t_k}(v)g_n(v)\mathrm dv+\max_{1\le k\le N}|f_n(t_k)-f(t_k)|+\omega(\eta).
\end{align*}
The right-hand side does not depend on $t$, so letting $n\to+\infty$, the pointwise convergence and $g_n\to g$ in the sense of distributions on $U$ give
\begin{equation*}
\limsup_{n\to+\infty}\sup_{t\in K}|f_n(t)-f(t)|\le\max_{1\le j\le N}\int\theta_{\eta,t_j}(v)g(v)\mathrm dv+\omega(\eta)\le 2\omega(\eta).
\end{equation*}
Finally, $\omega(\eta)\to 0$ as $\eta\to 0$, since $f$ and $G$ are uniformly continuous on the compact interval $K'$.
\end{proof}

\section{Proof of \texorpdfstring{\autoref{thm:ff-divergence}}{Theorem \getrefnumber{thm:ff-divergence}}}\label{sec:divergence}

\begin{lemma}\label{lem:unsmoothed-blowup}
Let $f\ne 0$ be a band-limited Schwartz function, and let $\alpha\in(0,1)$ be fixed. Then
\begin{equation*}
\limsup_{T\to+\infty}{1\over T^{1-\frac\alpha2}}\left|\sum_\gamma f\left(\frac\gamma T\right)T^{i\alpha\gamma}\right|=+\infty.
\end{equation*}
\end{lemma}

\begin{proof}
Put $\delta=T^{-1}$ and $x=T^\alpha$, and recall that $\widetilde W(i\gamma/T)=f(\gamma/T)$. By \eqref{eq:EF}, one has
\begin{equation*}
\sum_\gamma f\left(\frac\gamma T\right)x^{i\gamma}=-Tx^{-\frac12}\left(E_W(x,T^{-1})-A_W(x,T^{-1})\right)+O(\log T).
\end{equation*}
Since $\operatorname{supp}W\subset(0,+\infty)$, one has $W(x^{-T})=0$ for $T$ large, so \eqref{eq:A-pointwise} gives $A_W(x,T^{-1})=O(x^{-2})$. Hence, for $T$ large,
\begin{equation*}
\sum_\gamma f\left(\frac\gamma T\right)x^{i\gamma}=-Tx^{-\frac12}\sum_n\Lambda(n)W\left(\left(\frac nx\right)^T\right)+x^{\frac12}\widetilde W\left(\frac1T\right)+O\left(Tx^{-\frac52}+\log T\right).
\end{equation*}
Fix $u_0>0$ with $W(u_0)\ne 0$. For every large prime $p$, choose $T$ such that $x=T^\alpha=pu_0^{-1/T}$. Note that $W((n/x)^T)$ is nonzero only if $n=x+O(x/T)$. Since $x/T=o(1)$, only $n=p$ contributes for such $T$. Since $(p/x)^T=u_0$, we have
\begin{equation*}
\sum_\gamma f\left(\frac\gamma T\right)T^{i\alpha\gamma}=-T^{1-\frac\alpha2}W(u_0)\log p+O\left(T^{1-{5\alpha\over2}}+T^{\frac\alpha2}\right).
\end{equation*}
Since $1-\frac\alpha2>\max(1-{5\alpha\over2},\frac\alpha2)$ for $\alpha\in(0,1)$, the lemma follows.
\end{proof}

\begin{proof}[Proof of \autoref{thm:ff-divergence}]
With $\phi=1$, \eqref{eq:ffp-unnormalized} gives $K_{f,1}(\alpha,T)=\left|\sum_\gamma f(\gamma/T)T^{i\alpha\gamma}\right|^2$, while $\mathcal N_{f,1}(T)=(2\pi)^{-1}\|f\|_{L^2}^2T\log T$. Hence
\begin{equation*}
F_{f,1}(\alpha,T)={2\pi\over\|f\|_{L^2}^2}\left({1\over T^{1-\frac\alpha2}}\left|\sum_\gamma f\left(\frac\gamma T\right)T^{i\alpha\gamma}\right|\right)^2{T^{1-\alpha}\over\log T}.
\end{equation*}
Since $\alpha<1$, the last factor tends to $+\infty$, and by \autoref{lem:unsmoothed-blowup}, the middle factor is unbounded as $T\to+\infty$. This proves the conclusion.
\end{proof}

\section{Proof of \texorpdfstring{\autoref{thm:ffp-variance}}{Theorem \getrefnumber{thm:ffp-variance}}}\label{sec:ffp-variance}

\begin{lemma}\label{lem:ffp-bound}
For $f\in\mathcal S(\mathbb R)$ and $G\in C_c^\infty((0,+\infty))$, one has uniformly for $T,X\ge 1$ that
\begin{equation*}
\int_0^{+\infty}G\left(\frac xX\right)\left|\sum_\gamma f\left(\frac\gamma T\right)x^{i\gamma}\right|^2\mathrm dx\ll XT(\log 2T)^2.
\end{equation*}
\end{lemma}

\begin{proof}
Under the substitution $x=uX$, the left-hand side is
\begin{align*}
X\int_0^{+\infty}G(u)\left|\sum_\gamma f\left(\frac\gamma T\right)(uX)^{i\gamma}\right|^2\mathrm du
&=X\sum_{\gamma,\gamma'}f\left(\frac\gamma T\right)\overline f\left(\gamma'\over T\right)X^{i(\gamma-\gamma')}\int_0^{+\infty}G(u)u^{i(\gamma-\gamma')}\mathrm du \\
&=X\sum_{\gamma,\gamma'}f\left(\frac\gamma T\right)\overline f\left(\gamma'\over T\right)X^{i(\gamma-\gamma')}\widetilde G(1+i(\gamma-\gamma')) \\
&\ll X\sum_{\gamma,\gamma'}\min\left(1,{T^2\over\gamma^2}\right)\min\left(1,{1\over|\gamma-\gamma'|^2}\right).
\end{align*}
Now apply \autoref{lem:zero-sum}.
\end{proof}

\begin{lemma}\label{lem:Delta-properties}
Let $f,\phi$ be band-limited Schwartz functions with $f\ne 0$ and $\phi(0)\ne 0$. For $T\ge 2$ and $\alpha\in\mathbb R$, put $Q=W(x^{-T})\log T$,
\begin{equation}\label{eq:S-def}
S_{f,\phi}(\alpha,T)=T^{2-2\alpha}\int_0^{+\infty}\Phi\left(\frac x{T^\alpha}\right)\left(|Q|^2-2\Re\left(E_W(x,T^{-1})\overline Q\right)\right)\mathrm dx,
\end{equation}
and $\Delta_{f,\phi}(\alpha,T)=S_{f,\phi}(\alpha,T)/\mathcal N_{f,\phi}(T)$. Then the following hold:
\begin{enumerate}
\item $\Delta_{f,\phi}(\alpha,T)=0$ unless $|\alpha|\ll 1/\log T$.
\item $\Delta_{f,\phi}(\cdot,T)\to\delta_0$ in the sense of distributions on $\mathbb R$ as $T\to+\infty$.
\item Uniformly for $T\ge 2$, one has
\begin{equation*}
\int_\mathbb R|\Delta_{f,\phi}(\alpha,T)-\Delta_{f_-,\phi_-}(-\alpha,T)|\mathrm d\alpha\ll\frac1T.
\end{equation*}
\end{enumerate}
\end{lemma}

\begin{proof}
Since $W$ is compactly supported in $(0,+\infty)$, $Q$ vanishes unless $x=1+O(1/T)$, while $\Phi(x/T^\alpha)=0$ unless $x\asymp T^\alpha$. Hence, the integrand in \eqref{eq:S-def} vanishes unless $|\alpha|\ll 1/\log T$, which proves (i), and $T^{2-2\alpha}\asymp T^2$ whenever it does not vanish. For $x=1+O(1/T)$, the sum $\sum_n\Lambda(n)W((n/x)^T)$ vanishes when $T$ is large, so
\begin{equation*}
E_W(x,T^{-1})\overline Q=-T^{-1}x\widetilde W(T^{-1})\overline Q\ll T^{-1}\log T.
\end{equation*}
Since $|Q|^2\ll(\log T)^2$ and both are supported in a set of $x$ of measure $\ll T^{-1}$, it follows that
\begin{equation}\label{eq:Delta-L1}
\begin{aligned}
\int_\mathbb R T^{2-2\alpha}\int_0^{+\infty}\left|\Phi\left(\frac x{T^\alpha}\right)E_W(x,T^{-1})\overline Q\right|\mathrm dx\mathrm d\alpha&\ll T^2\cdot{1\over\log T}\cdot\frac1T\cdot{\log T\over T}=1, \\
\int_\mathbb R T^{2-2\alpha}\int_0^{+\infty}\left|\Phi\left(\frac x{T^\alpha}\right)\right||Q|^2\mathrm dx\mathrm d\alpha&\ll T^2\cdot{1\over\log T}\cdot\frac1T\cdot(\log T)^2=T\log T.
\end{aligned}
\end{equation}

For (ii), let $\eta\in C_c^\infty(\mathbb R)$. By the first bound in \eqref{eq:Delta-L1}, only $|Q|^2$ contributes to the main term of $\int\eta S_{f,\phi}$. Substituting $x=u^{-1/T}$ and then $\alpha=(\beta-T^{-1}\log u)/\log T$, so that $x/T^\alpha=e^{-\beta}$, one has
\begin{align*}
\int_\mathbb R\eta(\alpha)S_{f,\phi}(\alpha,T)\mathrm d\alpha
&=T\log T\int_\mathbb R\int_0^{+\infty}\eta\left({\beta-T^{-1}\log u\over\log T}\right)e^{-2\beta}\Phi(e^{-\beta}){|W(u)|^2\over u^{1-1/T}}\mathrm du\mathrm d\beta+O(T) \\
&=\eta(0)T\log T\cdot\widetilde\Phi(2)\int_0^{+\infty}{|W(u)|^2\over u}\mathrm du+O(T),
\end{align*}
where the last equality follows from
\begin{equation*}
\eta\left({\beta-T^{-1}\log u\over\log T}\right)=\eta(0)+O\left({1\over\log T}\right),\qquad u^{\frac1T}=1+O\left(\frac1T\right)
\end{equation*}
on the supports of $\Phi(e^{-\beta})$ and $W(u)$. By \eqref{eq:normalization-weights}, this reads
\begin{equation*}
\int_\mathbb R\eta(\alpha)S_{f,\phi}(\alpha,T)\mathrm d\alpha=\eta(0)\mathcal N_{f,\phi}(T)+O(T).
\end{equation*}
Dividing by $\mathcal N_{f,\phi}(T)\asymp T\log T$ gives (ii).

For (iii), note that $f_-(y)=\widetilde W(-iy)$ and $\phi_-(v)=\widetilde\Phi(2-iv)$, so the weights corresponding to $f_-,\phi_-$ are $W_-(u)=W(1/u)$ and $\Phi_-(u)=u^{-4}\Phi(1/u)$. With $Q_-=W_-(x^{-T})\log T=W(x^T)\log T$, the substitution $x\mapsto 1/x$ gives
\begin{align*}
T^{2+2\alpha}\int_0^{+\infty}\Phi_-(xT^\alpha)|Q_-|^2\mathrm dx
&=T^{2+2\alpha}\int_0^{+\infty}\left(\frac x{T^\alpha}\right)^4\Phi\left(\frac x{T^\alpha}\right)|W(x^{-T})|^2(\log T)^2{\mathrm dx\over x^2} \\
&=T^{2-2\alpha}\int_0^{+\infty}x^2\Phi\left(\frac x{T^\alpha}\right)|Q|^2\mathrm dx.
\end{align*}
Since $x^2=1+O(1/T)$ where $Q\ne 0$, the bounds \eqref{eq:Delta-L1} for $f,\phi$ and for $f_-,\phi_-$ give
\begin{equation*}
\int_\mathbb R|S_{f,\phi}(\alpha,T)-S_{f_-,\phi_-}(-\alpha,T)|\mathrm d\alpha\ll\frac1T\cdot T\log T+1\ll\log T.
\end{equation*}
Since $\mathcal N_{f_-,\phi_-}=\mathcal N_{f,\phi}\asymp T\log T$, dividing by $\mathcal N_{f,\phi}(T)$ gives (iii).
\end{proof}

\begin{proof}[Proof of \autoref{thm:ffp-variance}]
Throughout, write $T=\delta^{-1}$ and assume $T\ge 2$. Write \eqref{eq:EF} as $E_W(x,\delta)=P+Q+R$, where $P$ is the sum over zeros, $Q=W(x^{-1/\delta})\log\frac1\delta$ is the main part of $A_W(x,\delta)$, and
\begin{equation*}
R=A_W(x,\delta)-W(x^{-1/\delta})\log\frac1\delta+O\left(\delta x^{\frac12}\log\frac1\delta\right).
\end{equation*}
Then one has
\begin{equation}\label{eq:EW-decomposition}
|E_W(x,\delta)|^2=|P|^2+|R|^2+2\Re(P\overline R)+2\Re(E_W\overline Q)-|Q|^2.
\end{equation}
Fix a nonnegative $\Psi\in C_c^\infty((0,+\infty))$ with $|\Phi|\le\Psi$.

Eventually, we will show that the main term comes from $|P|^2$, but before that, we develop $L^2$-type estimates to handle the errors. By \autoref{lem:ffp-bound} with $G(u)=u\Psi(u)$, we know
\begin{equation*}
\int_0^{+\infty}\Psi\left(\frac xX\right)|P|^2\mathrm dx=\delta^2X\int_0^{+\infty}G\left(\frac xX\right)\left|\sum_\gamma f\left(\frac\gamma T\right)x^{i\gamma}\right|^2\mathrm dx\ll\delta X^2\left(\log\frac1\delta\right)^2.
\end{equation*}
For $R$, by \eqref{eq:A-L2}, one has
\begin{align*}
\int_0^{+\infty}\Psi\left(\frac xX\right)|R|^2\mathrm dx
&\ll\int_0^{+\infty}\Psi\left(\frac xX\right)\left|A_W(x,\delta)-W(x^{-1/\delta})\log\frac1\delta\right|^2\mathrm dx \\
&\qquad+\delta^2\left(\log\frac1\delta\right)^2\int_0^{+\infty}\Psi\left(\frac xX\right)x\mathrm dx \\
&\ll\delta X^{-3}+\delta^2X^2\left(\log\frac1\delta\right)^2.
\end{align*}
By the Cauchy--Schwarz inequality, it follows that
\begin{equation*}
\int_0^{+\infty}\Psi\left(\frac xX\right)|P\overline R|\mathrm dx\ll\delta X^{-\frac12}\log\frac1\delta+\delta^{\frac32}X^2\left(\log\frac1\delta\right)^2,
\end{equation*}
so \eqref{eq:EW-decomposition} gives
\begin{align*}
V_{\Phi,W}(X,\delta)
&=\int_0^{+\infty}\Phi\left(\frac xX\right)\left(|P|^2+2\Re(E_W\overline Q)-|Q|^2\right)\mathrm dx \\
&\qquad+O\left(\delta\log\frac1\delta+\delta^{\frac32}X^2\left(\log\frac1\delta\right)^2\right)
\end{align*}
uniformly for $0<\delta\le\frac12$ and $X\ge 1$. For the integral of $|P|^2$, expanding the square gives
\begin{align*}
\int_0^{+\infty}\Phi\left(\frac xX\right)|P|^2\mathrm dx
&=\delta^2\sum_{\gamma,\gamma'}f\left(\frac\gamma T\right)\overline f\left(\gamma'\over T\right)\int_0^{+\infty}\Phi\left(\frac xX\right)x^{1+i(\gamma-\gamma')}\mathrm dx \\
&=\delta^2X^2\sum_{\gamma,\gamma'}f\left(\frac\gamma T\right)\overline f\left(\gamma'\over T\right)X^{i(\gamma-\gamma')}\widetilde\Phi(2+i(\gamma-\gamma')).
\end{align*}
Since $\phi(v)=\widetilde\Phi(2+iv)$, comparing with \eqref{eq:ffp-unnormalized} gives
\begin{equation}\label{eq:ff-vM}
\begin{aligned}
V_{\Phi,W}(X,\delta)
&=\delta^2X^2K_{f,\phi}\left({\log X\over\log(1/\delta)},\frac1\delta\right)+\int_0^{+\infty}\Phi\left(\frac xX\right)\left(2\Re(E_W\overline Q)-|Q|^2\right)\mathrm dx \\
&\qquad+O\left(\delta\log\frac1\delta+\delta^{\frac32}X^2\left(\log\frac1\delta\right)^2\right)
\end{aligned}
\end{equation}
uniformly for $0<\delta\le\frac12$ and $X\ge 1$. Equivalently, putting $X=T^\alpha$ in \eqref{eq:ff-vM}, one has for $\alpha\ge 0$ and $T\ge 2$ that
\begin{equation}\label{eq:K-expansion}
K_{f,\phi}(\alpha,T)=T^{2-2\alpha}V_{\Phi,W}(T^\alpha,T^{-1})+S_{f,\phi}(\alpha,T)+O\left(T^{1-2\alpha}\log T+T^{\frac12}(\log T)^2\right),
\end{equation}
where $S_{f,\phi}$ is as in \eqref{eq:S-def}, since $Q=W(x^{-T})\log T$ when $\delta=T^{-1}$. Since $\mathcal N_{f,\phi}(T)\asymp T\log T$, the error term satisfies
\begin{equation*}
{T^{1-2\alpha}\log T+T^{\frac12}(\log T)^2\over\mathcal N_{f,\phi}(T)}\ll T^{-2\alpha}+T^{-\frac12}\log T,
\end{equation*}
as claimed, with $\Delta_{f,\phi}=S_{f,\phi}/\mathcal N_{f,\phi}$ as in \autoref{lem:Delta-properties}.
\end{proof}

\section{Proof of \texorpdfstring{\autoref{thm:ffp-ramp}}{Theorem \getrefnumber{thm:ffp-ramp}}}\label{sec:ramp}

\begin{proof}[Proof of \autoref{thm:ffp-ramp}]
We first evaluate the variance $V_{\Phi,W}$ and then transfer the result to the form factor via \autoref{thm:ffp-variance}. For $\alpha\in[0,1]$, put $X=T^\alpha$ and $\delta=T^{-1}$, so that $\delta X=T^{\alpha-1}\le 1$. We show that
\begin{equation*}
V_{\Phi,W}(X,\delta)=\kappa_{\Phi,W}\delta X^2\log X+O(\delta X^2).
\end{equation*}
By \autoref{lem:variance-expansion}, it suffices to bound $\Sigma_1$ and $\Sigma_2$.

By \autoref{lem:Ih-properties}(ii) and (iii), a term of $\Sigma_1$ is nonzero only if $m\asymp X$ and $h\ll\delta X$, and $I_h(m;X,\delta)\ll\delta X$. Since $\delta X\le 1$, only $h\ll 1$ contribute. Moreover, there exists $Y\asymp X$ with $Y\ge 2$ such that only $m\le Y$ and $h\le Y$ contribute. Hence
\begin{equation*}
\Sigma_1\ll\delta X\sum_{1\le h\ll 1}\sum_{m\le Y}\Lambda(m)\Lambda(m+h).
\end{equation*}
By an upper bound sieve (see, e.g.,~\cite[Theorem~3.11]{HalberstamRichertSieve1974}), one has
\begin{equation*}
\sum_{m\le Y}\Lambda(m)\Lambda(m+h)\ll\mathfrak S(h)Y+Y^{\frac12}(\log Y)^2
\end{equation*}
uniformly for $Y\ge 2$ and $1\le h\le Y$. Since $Y\asymp X$, it follows that
\begin{equation*}
\Sigma_1\ll\delta X\sum_{1\le h\ll 1}\left(\mathfrak S(h)X+X^{\frac12}(\log 2X)^2\right)\ll\delta X^2.
\end{equation*}
By \autoref{lem:V-properties}(i), one has $\Sigma_2\ll\delta^2X^3$. Combining these estimates with \autoref{lem:variance-expansion}, one has
\begin{align*}
V_{\Phi,W}(X,\delta)
&=\kappa_{\Phi,W}\delta X^2\log X+O\left(\delta X^2+\delta^2X^{\frac52}+\delta^2X^3\right) \\
&=\kappa_{\Phi,W}\delta X^2\log X+O(\delta X^2),
\end{align*}
since $\delta X\le 1$. By \eqref{eq:normalization-weights}, it follows that
\begin{equation*}
T^{2-2\alpha}V_{\Phi,W}(T^\alpha,T^{-1})=\alpha\mathcal N_{f,\phi}(T)+O(T),
\end{equation*}
so \eqref{eq:K-expansion} becomes
\begin{equation}\label{eq:ramp-half}
K_{f,\phi}(\alpha,T)=\alpha\mathcal N_{f,\phi}(T)+S_{f,\phi}(\alpha,T)+O\left(T^{1-2\alpha}\log T+T\right)
\end{equation}
uniformly for $T\ge 2$ and $\alpha\in[0,1]$. Dividing \eqref{eq:ramp-half} by $\mathcal N_{f,\phi}(T)\asymp T\log T$ gives the conclusion.
\end{proof}

\begin{remark}
By \autoref{lem:Ih-properties}(ii), $\Sigma_1=0$ for all sufficiently large $T$, uniformly on compact subsets of $[0,1)$. This suggests that Montgomery restricted \eqref{eq:montgomery-ramp} to this range because the analog of $\Sigma_1$ vanishes there, so that only the diagonal term is left. At the endpoint $\alpha=1$, Goldston bounded the analog of $\Sigma_1$ by an upper-bound sieve estimate for prime twins, as we did above.
\end{remark}

\section{Proofs of \texorpdfstring{\autoref{cor:ffp-delta}}{Corollary \getrefnumber{cor:ffp-delta}} and \texorpdfstring{\autoref{cor:pcc-weak}}{Corollary \getrefnumber{cor:pcc-weak}}}\label{sec:pcc-weak}

\begin{proof}[Proof of \autoref{cor:ffp-delta}]
Let $\eta\in C_c^\infty(\mathbb R)$ with $\operatorname{supp}\eta\subset[-1,1]$. For $\alpha\in[0,1]$, \autoref{thm:ffp-ramp} gives
\begin{equation*}
F_{f,\phi}(\alpha,T)=\Delta_{f,\phi}(\alpha,T)+|\alpha|+O\left(T^{-2|\alpha|}+{1\over\log T}\right).
\end{equation*}
For $\alpha\in[-1,0]$, \eqref{eq:ffp-symmetry} and \autoref{thm:ffp-ramp} applied to $f_-,\phi_-$ give
\begin{equation*}
F_{f,\phi}(\alpha,T)=\Delta_{f_-,\phi_-}(-\alpha,T)+|\alpha|+O\left(T^{-2|\alpha|}+{1\over\log T}\right).
\end{equation*}
Integrating against $\eta$ and replacing $\Delta_{f_-,\phi_-}(-\alpha,T)$ by $\Delta_{f,\phi}(\alpha,T)$ for $\alpha\in[-1,0]$, one has
\begin{align*}
\int_\mathbb R\eta(\alpha)F_{f,\phi}(\alpha,T)\mathrm d\alpha
&=\int_\mathbb R\eta(\alpha)\Delta_{f,\phi}(\alpha,T)\mathrm d\alpha+\int_\mathbb R|\alpha|\eta(\alpha)\mathrm d\alpha \\
&\qquad+O\left(\int_\mathbb R|\Delta_{f,\phi}(\alpha,T)-\Delta_{f_-,\phi_-}(-\alpha,T)|\mathrm d\alpha+\int_{-1}^1T^{-2|\alpha|}\mathrm d\alpha+{1\over\log T}\right) \\
&=\int_\mathbb R\eta(\alpha)\Delta_{f,\phi}(\alpha,T)\mathrm d\alpha+\int_\mathbb R|\alpha|\eta(\alpha)\mathrm d\alpha+O\left({1\over\log T}\right),
\end{align*}
where the last step uses \autoref{lem:Delta-properties}(iii) and $\int_{-1}^1T^{-2|\alpha|}\mathrm d\alpha\ll 1/\log T$. By \autoref{lem:Delta-properties}(ii), the first integral on the right-hand side tends to $\eta(0)$.
\end{proof}

\begin{lemma}\label{lem:ffp-limit}
Let $B\ge 1$, and assume that $\lim_{T\to+\infty}F_{f,\phi}(\alpha,T)=1$ uniformly for $\alpha\in[1,B]$. Then, for every $\eta\in C_c^\infty(\mathbb R)$ with $\operatorname{supp}\eta\subset[-B,B]$, one has
\begin{equation*}
\lim_{T\to+\infty}\int_\mathbb R\eta(\alpha)F_{f,\phi}(\alpha,T)\mathrm d\alpha=\eta(0)+\int_\mathbb R\eta(\alpha)\min(|\alpha|,1)\mathrm d\alpha.
\end{equation*}
\end{lemma}

\begin{proof}
Let $\eta\in C_c^\infty(\mathbb R)$ with $\operatorname{supp}\eta\subset[-B,B]$. By a smooth partition of unity, write $\eta=\eta_0+\eta_1$, where $\operatorname{supp}\eta_0\subset[-1,1]$ and $\operatorname{supp}\eta_1\subset[-B,-\frac12]\cup[\frac12,B]$. The contribution of $\eta_0$ is given by \autoref{cor:ffp-delta}. For $\eta_1$, \autoref{thm:ffp-ramp}, \autoref{lem:Delta-properties}(i), and our assumption give $F_{f,\phi}(\alpha,T)\to\min(\alpha,1)$ uniformly for $\frac12\le\alpha\le B$. The same holds for $f_-,\phi_-$, so \eqref{eq:ffp-symmetry} gives $F_{f,\phi}(\alpha,T)\to\min(|\alpha|,1)$ uniformly for $\frac12\le|\alpha|\le B$. This gives the contribution of $\eta_1$. Adding the two contributions gives the claim.
\end{proof}

\begin{proof}[Proof of \autoref{cor:pcc-weak}]
Let $\eta\in C_c^\infty(\mathbb R)$ with $\operatorname{supp}\eta\subset[-B,B]$. Choose an even band-limited Schwartz function $\phi$ with $\phi(0)=1$. Since $T^{i\alpha(\gamma-\gamma')}=e(\alpha(\gamma-\gamma')\log T/2\pi)$, expanding \eqref{eq:ffp-unnormalized} gives
\begin{equation}\label{eq:eta-expansion}
\int_\mathbb R\eta(\alpha)K_{f,\phi}(\alpha,T)\mathrm d\alpha=\sum_{\gamma,\gamma'}f\left(\frac\gamma T\right)\overline f\left(\gamma'\over T\right)\hat\eta\left(-{(\gamma-\gamma')\log T\over2\pi}\right)\phi(\gamma-\gamma'),
\end{equation}
and likewise with $\phi$ replaced by $1$. Since $\mathcal N_{f,\phi}(T)=\mathcal N_{f,1}(T)$, it follows that
\begin{equation}\label{eq:phi-removal}
\begin{aligned}
&\int_\mathbb R\eta(\alpha)F_{f,1}(\alpha,T)\mathrm d\alpha-\int_\mathbb R\eta(\alpha)F_{f,\phi}(\alpha,T)\mathrm d\alpha \\
&\qquad={1\over\mathcal N_{f,1}(T)}\sum_{\gamma,\gamma'}f\left(\frac\gamma T\right)\overline f\left(\gamma'\over T\right)\hat\eta\left(-{(\gamma-\gamma')\log T\over2\pi}\right)(1-\phi(\gamma-\gamma')).
\end{aligned}
\end{equation}
Since $\phi$ is even, it follows from Taylor that $1-\phi(u)\ll\min(1,u^2)$. Combining this with the rapid decay of $\hat\eta$ and $f$, the sum in \eqref{eq:phi-removal} is
\begin{align*}
&\ll\sum_{\gamma,\gamma'}\min\left(1,{T^2\over\gamma^2}\right)\min\left(1,{1\over|\gamma-\gamma'|^2(\log T)^2}\right)\min(1,|\gamma-\gamma'|^2) \\
&\le{1\over(\log T)^2}\sum_{\gamma,\gamma'}\min\left(1,{T^2\over\gamma^2}\right)\min\left(1,{1\over|\gamma-\gamma'|^2}\right)\ll T,
\end{align*}
where the final bound follows from \autoref{lem:zero-sum}. Since $\mathcal N_{f,1}(T)\asymp T\log T$, the left-hand side of \eqref{eq:phi-removal} is $O(1/\log T)$. Now \autoref{lem:ffp-limit} gives
\begin{equation*}
\lim_{T\to+\infty}\int_\mathbb R\eta(\alpha)F_{f,1}(\alpha,T)\mathrm d\alpha=\eta(0)+\int_\mathbb R\eta(\alpha)\min(|\alpha|,1)\mathrm d\alpha.
\end{equation*}
This proves \eqref{eq:ff-limit}, and \eqref{eq:pc-limit} follows by taking $\eta=\hat g$ in \eqref{eq:eta-expansion} with $\phi=1$. Finally, \autoref{conj:pcc-strong} gives the hypothesis for every $B\ge 1$, which proves the last assertion.
\end{proof}

\section{Proof of \texorpdfstring{\autoref{thm:A-correspondence}}{Theorem \getrefnumber{thm:A-correspondence}}}\label{sec:A-correspondence}

\begin{proof}[Proof of \autoref{thm:A-correspondence}]
We adapt the method of Saffari--Vaughan~\cite{SaffariVaughanFractionalPartsII1977} used by Goldston--Montgomery~\cite[p.~200]{GoldstonMontgomeryPairCorrelation1987} to our smoothed setting. We first show (i)$\implies$(ii) by passing through the statement
\begin{equation}\label{eq:vA-average}
\int_0^{+\infty}\Theta\left(\frac hH\right)U_{\Psi,W}(X,h)\mathrm dh=\lambda_{\Psi,W}H^2X\log\frac XH\int_0^{+\infty}v\Theta(v)\mathrm dv+o\left(H^2X\log\frac XH\right)
\end{equation}
for each $\Psi,W,\Theta\in C_c^\infty((0,+\infty))$ as $X\to+\infty$ and uniformly for $1\le H\le X^{1-\frac1B}$.

\emph{(i)$\implies$\eqref{eq:vA-average}.} Assume (i), and let $\operatorname{supp}\Psi\subset[a,b]$ and $\operatorname{supp}\Theta\subset[c,d]$ for some $a,b,c,d>0$.

We first make (i) uniform over compact families of test functions. For a compact interval $I\subset(0,+\infty)$, we regard $C_c^\infty(I)$ as a real Fr\'echet space. For compact intervals $I,J\subset(0,+\infty)$, $X>1$, and $\delta\in(0,1)$, define $L_{X,\delta}:C_c^\infty(I)\times C_c^\infty(J)\times C_c^\infty(J)\to\mathbb C$ by
\begin{equation*}
\begin{aligned}
L_{X,\delta}(\Phi_0,W_1,W_2)
&={1\over\delta X^2\log(1/\delta)}\int_0^{+\infty}\Phi_0\left(\frac xX\right)E_{W_1}(x,\delta)\overline{E_{W_2}(x,\delta)}\mathrm dx \\
&\qquad-\int_0^{+\infty}{W_1(u)\overline{W_2(u)}\over u}\mathrm du\int_0^{+\infty}u\Phi_0(u)\mathrm du.
\end{aligned}
\end{equation*}
Since $W\mapsto E_W(x,\delta)$ is linear, $L_{X,\delta}$ is a continuous real trilinear form. For every $\Phi_0\in C_c^\infty(I)$ and $W_0\in C_c^\infty(J)$, (i) gives $L_{X,\delta}(\Phi_0,W_0,W_0)\to 0$ as $X\to+\infty$ uniformly for $X^{-1}\le\delta\le X^{-1/B}$. By polarization, it follows that $L_{X,\delta}(\Phi_0,W_1,W_2)\to 0$ in the same sense for every $\Phi_0\in C_c^\infty(I)$ and $W_1,W_2\in C_c^\infty(J)$. By \autoref{lem:multilinear-o}, we conclude that $L_{X,\delta}\to 0$ as $X\to+\infty$, uniformly on compact subsets of $C_c^\infty(I)\times C_c^\infty(J)\times C_c^\infty(J)$ and for $X^{-1}\le\delta\le X^{-1/B}$.

Next, we rewrite the left-hand side of \eqref{eq:vA-average}. By Fubini's theorem and the substitution $h=\delta x$, one has
\begin{align*}
\int_0^{+\infty}\Theta\left(\frac hH\right)U_{\Psi,W}(X,h)\mathrm dh
&=\int_0^{+\infty}x\Psi\left(\frac xX\right)\int_0^{+\infty}\Theta\left({\delta x\over H}\right)|E_W(x,\delta)|^2\mathrm d\delta\mathrm dx \\
&=H\int_0^{+\infty}G\left(\frac xX\right)\int_0^{+\infty}\Theta\left({tx\over X}\right)\left|E_W\left(x,{tH\over X}\right)\right|^2\mathrm dt\mathrm dx,
\end{align*}
where $G(u)=u\Psi(u)$, and we substituted $\delta=tH/X$. For $t>0$, put $W_t(u)=W(u^{1/t})$. Then
\begin{equation*}
W_t\left(\left(\frac nx\right)^{X/H}\right)=W\left(\left(\frac nx\right)^{X/(tH)}\right),
\end{equation*}
so $E_W(x,tH/X)=E_{W_t}(x,H/X)$, and putting $G_t(u)=G(u)\Theta(tu)$, one has
\begin{equation}\label{eq:vA-average-V}
\int_0^{+\infty}\Theta\left(\frac hH\right)U_{\Psi,W}(X,h)\mathrm dh=H\int_{c/b}^{d/a}V_{G_t,W_t}\left(X,\frac HX\right)\mathrm dt,
\end{equation}
since $G_t=0$ unless $t\in[c/b,d/a]$.

The functions $G_t$ are supported in $[a,b]$, and the functions $W_t$ with $t\in[c/b,d/a]$ are supported in a fixed compact interval $J\subset(0,+\infty)$. Since $(t,u)\mapsto G_t(u)$ and $(t,u)\mapsto W_t(u)$ are smooth, $t\mapsto(G_t,W_t,W_t)$ is continuous from $[c/b,d/a]$ to $C_c^\infty([a,b])\times C_c^\infty(J)\times C_c^\infty(J)$, so its image is compact. Since $1\le H\le X^{1-\frac1B}$ is equivalent to $X^{-1}\le H/X\le X^{-1/B}$, the uniform version of (i) gives
\begin{equation*}
V_{G_t,W_t}\left(X,\frac HX\right)=\kappa_{G_t,W_t}HX\log\frac XH+o\left(HX\log\frac XH\right)
\end{equation*}
uniformly for $t\in[c/b,d/a]$ and $1\le H\le X^{1-\frac1B}$. Substituting $v=r^t$, one has
\begin{equation*}
\kappa_{G_t,W_t}=\int_0^{+\infty}{|W_t(v)|^2\over v}\mathrm dv\int_0^{+\infty}uG_t(u)\mathrm du=t\int_0^{+\infty}{|W(r)|^2\over r}\mathrm dr\int_0^{+\infty}u^2\Psi(u)\Theta(tu)\mathrm du.
\end{equation*}
Therefore, by \eqref{eq:vA-average-V}, the left-hand side of \eqref{eq:vA-average} is
\begin{equation*}
H^2X\log\frac XH\left(\int_0^{+\infty}{|W(r)|^2\over r}\mathrm dr\int_0^{+\infty}\int_0^{+\infty}tu^2\Psi(u)\Theta(tu)\mathrm du\mathrm dt+o(1)\right).
\end{equation*}
Substituting $v=tu$ in the inner integral over $t$, one has
\begin{align*}
\int_0^{+\infty}\int_0^{+\infty}tu^2\Psi(u)\Theta(tu)\mathrm du\mathrm dt
&=\int_0^{+\infty}u^2\Psi(u)\int_0^{+\infty}t\Theta(tu)\mathrm dt\mathrm du \\
&=\int_0^{+\infty}\Psi(u)\mathrm du\int_0^{+\infty}v\Theta(v)\mathrm dv,
\end{align*}
which gives \eqref{eq:vA-average}.

\emph{\eqref{eq:vA-average}$\implies$(ii).} Assume \eqref{eq:vA-average}. The assertion of (ii) is linear in $\Psi$, and every $\Psi\in C_c^\infty((0,+\infty))$ is a linear combination of nonnegative functions in $C_c^\infty((0,+\infty))$. Moreover, (ii) is trivial for $W=0$. Hence, we may assume that $\Psi\ge 0$, $\Psi\ne 0$, and $W\ne 0$, so that $\lambda_{\Psi,W}>0$.

Let $\mathcal L$ denote the operator $(\mathcal LW)(u)=u\log u\,W'(u)$, which maps $C_c^\infty((0,+\infty))$ to itself. For $1\le H\le X^{1-\frac1B}$ and $r>0$, put
\begin{equation*}
f_W(r;X,H)={U_{\Psi,W}(X,rH)\over\lambda_{\Psi,W}HX\log(X/H)}.
\end{equation*}
Substituting $h=rH$ in \eqref{eq:vA-average} gives
\begin{equation*}
\int_0^{+\infty}\Theta(r)f_W(r;X,H)\mathrm dr=\int_0^{+\infty}r\Theta(r)\mathrm dr+o(1)
\end{equation*}
for every $\Theta\in C_c^\infty((0,+\infty))$, uniformly for $1\le H\le X^{1-\frac1B}$. In other words, $f_W(r;X,H)\to r$ in the sense of distributions on $(0,+\infty)$. Since $\mathcal LW\ne 0$, the same holds with $W$ replaced by $\mathcal LW$.

Next, we bound the derivative of $f_W$ in $r$. Since
\begin{equation*}
{\partial\over\partial r}W\left(\left(\frac nx\right)^{x/(rH)}\right)=-\frac1r(\mathcal LW)\left(\left(\frac nx\right)^{x/(rH)}\right),
\end{equation*}
and integration by parts gives $\widetilde{\mathcal LW}(s)=-\widetilde W(s)-s\widetilde W'(s)$, one has
\begin{equation*}
{\partial\over\partial r}D_W(x,rH)=-\frac1rD_{\mathcal LW}(x,rH).
\end{equation*}
Hence
\begin{equation*}
{\partial\over\partial r}U_{\Psi,W}(X,rH)=-\frac2r\int_0^{+\infty}\Psi\left(\frac xX\right)\Re\left[D_W(x,rH)\overline{D_{\mathcal LW}(x,rH)}\right]\mathrm dx.
\end{equation*}
Since $\Psi\ge 0$ and $2|\alpha\beta|\le|\alpha|^2+|\beta|^2$, we obtain
\begin{equation*}
\left|{\partial\over\partial r}f_W(r;X,H)\right|\le{f_W(r;X,H)+\mu f_{\mathcal LW}(r;X,H)\over r},\qquad\mu={\lambda_{\Psi,\mathcal LW}\over\lambda_{\Psi,W}}.
\end{equation*}
The right-hand side is nonnegative and tends to $1+\mu$ in the sense of distributions on $(0,+\infty)$. Therefore, \autoref{lem:distributional-to-uniform} shows that $f_W(r;X,H)\to r$ as $X\to+\infty$ locally uniformly in $r\in(0,+\infty)$ and uniformly for $1\le H\le X^{1-\frac1B}$. Taking $r=1$ gives \eqref{eq:vA-asymp} uniformly for $1\le H\le X^{1-\frac1B}$, which is (ii).

Conversely, (ii)$\implies$(i) is proved by first establishing the intermediate statement that
\begin{equation*}
\int_0^{+\infty}\Theta\left(\frac\delta\Delta\right)V_{\Phi,W}(X,\delta)\mathrm d\delta=\kappa_{\Phi,W}\Delta^2X^2\log\frac1\Delta\int_0^{+\infty}v\Theta(v)\mathrm dv+o\left(\Delta^2X^2\log\frac1\Delta\right)
\end{equation*}
for each $\Phi,W,\Theta\in C_c^\infty((0,+\infty))$ as $X\to+\infty$ and uniformly for $X^{-1}\le\Delta\le X^{-1/B}$. With $H=\Delta X$ and $W_t(u)=W(u^{1/t})$ as above, the substitutions $\delta=h/x$ and $h=tH$ give
\begin{equation*}
\int_0^{+\infty}\Theta\left(\frac\delta\Delta\right)V_{\Phi,W}(X,\delta)\mathrm d\delta=\Delta\int_0^{+\infty}U_{\Psi_t,W_t}(X,H)\mathrm dt,\qquad\Psi_t(u)={\Phi(u)\over u}\Theta\left(\frac tu\right).
\end{equation*}
The rest is proved in the same way, with the roles of $U$ and $V$ exchanged.
\end{proof}

\section{Proof of \texorpdfstring{\autoref{cor:HL-pcc}}{Corollary \getrefnumber{cor:HL-pcc}}}\label{sec:HL}

\begin{proof}[Proof of \autoref{cor:HL-pcc}]
The last assertion follows from the first by \autoref{cor:pcc-weak}. By \autoref{cor:correspondence}, the first assertion follows once \eqref{eq:vM-asymp} holds uniformly for $X^{-1}\le\delta\le X^{-1/2-2\varepsilon}$ for every $\varepsilon>0$. By \autoref{lem:variance-expansion}, it remains to evaluate $\Sigma_1-\Sigma_2$.

By \autoref{lem:Ih-properties}(ii), a term of $\Sigma_1$ is nonzero only if $m\asymp X$ and $h\ll\delta X$. Write
\begin{equation*}
R_h(t)=\sum_{m\le t}\Lambda(m)\Lambda(m+h)-\mathfrak S(h)t.
\end{equation*}
Since $I_h(\cdot;X,\delta)$ is continuously differentiable and vanishes unless $t\asymp X$, partial summation gives
\begin{equation}\label{eq:HL-partial-summation}
\sum_m\Lambda(m)\Lambda(m+h)I_h(m;X,\delta)=\mathfrak S(h)\int_0^{+\infty}I_h(t;X,\delta)\mathrm dt-\int_0^{+\infty}R_h(t)\partial_tI_h(t;X,\delta)\mathrm dt.
\end{equation}
For $1\le h\ll X^{1/2-2\varepsilon}$ and $t\asymp X$, one has $h\le t^{1/2}$ when $X$ is large, so \eqref{eq:HL-sqrt} gives $R_h(t)=O(t^{1/2+\varepsilon})$ uniformly in such $h$ and $t$. Every $h$ in $\Sigma_1$ lies in this range, since $h\ll\delta X\le X^{1/2-2\varepsilon}$. By \autoref{lem:Ih-properties}(ii) and (iii), $\partial_tI_h(t;X,\delta)\ll\delta$ and vanishes unless $t\asymp X$, so the last integral is $O(\delta X^{3/2+\varepsilon})$.

By \autoref{lem:V-properties}(iii), the first integral on the right-hand side of \eqref{eq:HL-partial-summation} is $\delta X^2V_\delta(h/(\delta X))$. Summing over $1\le h\ll\delta X$, one has
\begin{equation*}
\Sigma_1=2\delta X^2\sum_{h\ge 1}\mathfrak S(h)V_\delta\left({h\over\delta X}\right)+O\left(\delta^2X^{\frac52+\varepsilon}\right).
\end{equation*}
Hence
\begin{equation}\label{eq:HL-Sigma-difference}
\Sigma_1-\Sigma_2=2\delta X^2\left(\sum_{h\ge 1}\mathfrak S(h)V_\delta\left({h\over\delta X}\right)-\delta X\int_0^{+\infty}V_\delta(z)\mathrm dz\right)+O\left(\delta^2X^{\frac52+\varepsilon}\right).
\end{equation}

Since $\mathfrak S(h)\ge 0$, applying \autoref{lem:singular-series} to a fixed nonnegative majorant of the indicator function of $[0,1]$ gives $\sum_{h\le N}\mathfrak S(h)\ll N$. By \autoref{lem:V-properties}(i) and (ii), one has $V_\delta(z)=V_0(z)+O(\delta)$ uniformly for $z\ge 0$, and $V_\delta(z)=0$ unless $z\ll 1$, with an implied constant independent of $\delta\in[0,1]$. Hence
\begin{equation}\label{eq:HL-V0-replacement}
\begin{aligned}
&\sum_{h\ge 1}\mathfrak S(h)V_\delta\left({h\over\delta X}\right)-\delta X\int_0^{+\infty}V_\delta(z)\mathrm dz \\
&=\sum_{h\ge 1}\mathfrak S(h)V_0\left({h\over\delta X}\right)-\delta X\int_0^{+\infty}V_0(z)\mathrm dz+O(\delta^2X).
\end{aligned}
\end{equation}
By \autoref{lem:V-properties}(i), one has $V_0\in C_c^\infty([0,+\infty))$. Moreover,
\begin{equation*}
V_0(0)=\int_0^{+\infty}y\Phi(y)\mathrm dy\int_0^{+\infty}{|W(v)|^2\over v}\mathrm dv=\kappa_{\Phi,W}.
\end{equation*}
Finally, \autoref{lem:singular-series} with $Y=\delta X\ge 1$ and $V=V_0$ gives
\begin{equation*}
\sum_{h\ge 1}\mathfrak S(h)V_0\left({h\over\delta X}\right)=\delta X\int_0^{+\infty}V_0(z)\mathrm dz-\frac12\kappa_{\Phi,W}\log(\delta X)+O(1).
\end{equation*}
Therefore, by \eqref{eq:HL-Sigma-difference}, \eqref{eq:HL-V0-replacement}, and the last display, one has
\begin{equation*}
\Sigma_1-\Sigma_2=-\kappa_{\Phi,W}\delta X^2\log(\delta X)+O\left(\delta X^2+\delta^2X^{\frac52+\varepsilon}+\delta^3X^3\right).
\end{equation*}
Combining this with \autoref{lem:variance-expansion}, one has
\begin{align*}
V_{\Phi,W}(X,\delta)
&=\kappa_{\Phi,W}\delta X^2\log\frac1\delta+O\left(\delta X^2+\delta^2X^{\frac52+\varepsilon}+\delta^3X^3\right) \\
&=\kappa_{\Phi,W}\delta X^2\log\frac1\delta+O(\delta X^2),
\end{align*}
since $\delta\le X^{-1/2-2\varepsilon}$. This completes the proof of \eqref{eq:vM-asymp}.
\end{proof}

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}